\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[titles]{tocloft}
\usepackage{tikz}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{linkviolet}{RGB}{72,56,141}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    bookmarksnumbered=true,
    pdflang=en,
    pdftitle={Moufang geometry IX: Fano lines and spherical averages},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\ifdefined\pdfinfoomitdate
    \pdftrailerid{}
\fi

\title{Moufang geometry\\IX: Fano lines and spherical averages}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}

\maketitle

\begin{abstract}
We recover the triple sign of a signed Arf sphere from its character space and, with at least $2$ labels, its semigroup from limits of irreducible matrix points. For the octonions the Fano lines specify $7$ quaternionic averages on $S^7$. Together they detect every quadratic and miss $35$ quartic harmonics. Rotations by $G_2$ recover the even part with sharp Sobolev shift $3/2$. The least numbers of sections for quadratics, quartics and sextics are $3,4,5$. We construct an exact quartic design with $399$ sections from the integral octonions. Linear weights restore the odd part.
\end{abstract}

\begin{figure}[!b]
\footnotesize
\raggedright
\rule{.28\textwidth}{.4pt}\par
\vspace{2pt}
\end{figure}

\begingroup
\color{linkred}
\hypersetup{linkcolor=linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\advance\baselineskip by 0pt plus .35pt minus .25pt
\setlength{\parskip}{2.1pt plus 1.4pt minus .55pt}
\setlength{\abovedisplayskip}{5.4pt plus 1.5pt minus 1.6pt}
\setlength{\belowdisplayskip}{5.4pt plus 1.5pt minus 1.6pt}
\setlength{\belowdisplayshortskip}{4pt plus 1.2pt minus 1pt}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Choose some triples of distinct coordinates on the unit sphere of $\mathbb C^N$. For each triple require at least one of its coordinates to vanish. For instance
$$\{z_1 z_2 z_3=0\}=\{z_1=0\}\cup\{z_2=0\}\cup\{z_3=0\}$$
is a union of $3$ coordinate spheres. Can we recover the chosen triples from the topology of the solution set, with the coordinates forgotten?

Put $\varepsilon_{ijk}=-1$ on the chosen triples and $+1$ on all others, including repetitions. For scalar coordinates the signed half-commutation rule \cite{ban} reads
$$z_i z_j^*z_k=\varepsilon_{ijk}z_k z_j^*z_i\quad\Longleftrightarrow\quad (1-\varepsilon_{ijk})z_i\bar z_j z_k=0$$
so our solution set is the character space $X_2(\varepsilon)$. Write $\varepsilon\sim\varepsilon'$ for equality up to relabeling.

For an alternating trilinear form $A$ on a finite binary space take the nonzero vectors as labels and the sign $(-1)^{A(a,b,c)}$. Denote the corresponding real solution set by $X_1(A)$.

For operator coordinates the signed Arf sphere algebra $B(S,\varepsilon)$ has additional relations on longer words. A numerical Arf semigroup $S$ specifies which crossings are allowed~\cite{arf0}. Does the algebra remember $S$?

\begin{samepage}
\begin{theoremA}
The character spaces satisfy
$$
\begin{aligned}
X_2(\varepsilon)\simeq X_2(\varepsilon')&\quad\Longleftrightarrow\quad \varepsilon\sim\varepsilon'\\
X_1(A)\simeq X_1(A')&\quad\Longleftrightarrow\quad A=T^*A'\text{ for a linear isomorphism }T
\end{aligned}
$$
where $\simeq$ denotes homeomorphism. With at least $2$ labels we have
$$B(S,\varepsilon)\simeq B(S',\varepsilon')\quad\Longleftrightarrow\quad S=S'\ \text{ and }\ \varepsilon\sim\varepsilon'$$
as unital $C^*$-algebras, with no choice of generators marked.
\end{theoremA}
\end{samepage}

In $X_2$ keep the points with a Euclidean neighborhood. Closing each connected component gives a maximal coordinate sphere. All $S$ give the same characters. To recover $S$ we ask which direct sums of characters are limits of irreducible representations. If $S$ misses at most $B\ge1$ integers in $\mathbb N_0$, sizes up to $2B+1$ suffice. If all gaps are at most $F$, the optimal cutoff is $F+1$ for $2\le F\le5$. With the coordinate span marked, we can test $d\in S$ for $d\ge1$ in size $2d$, optimal in the worst case.

For $A=\det$ on $\mathbb F_2^3$ the positive triples of distinct labels are the $7$ Fano lines $\{a,b,a+b\}$. What do these lines tell us about the octonions?

The unit octonions form a Moufang loop~\cite{Moufang}, with a unit, bijective left and right translations and the identity
$$(xy)(zx)=(x(yz))x$$
for all $x,y,z$. Any $2$ of the $16$ signed basis units generate a group. In a basis with the recovered labeling, $3$ distinct imaginary units associate exactly when they lie on a line.

The units on a line and $1$ span a quaternion algebra $Q$. For $y\in S^7$ put
$$A_Q f(y)=\int_{Q\cap S^7} f(yq)\,dq$$
with $dq$ uniform probability on the unit quaternions.
\begin{center}
\begin{tikzpicture}[scale=1.15,every node/.style={font=\footnotesize}]
\coordinate (A) at (90:1.5); \coordinate (B) at (210:1.5); \coordinate (C) at (330:1.5);
\coordinate (D) at (150:.75); \coordinate (E) at (30:.75); \coordinate (F) at (270:.75); \coordinate (O) at (0,0);
\draw[thick,citeblue] (A)--(B) (B)--(C) (C)--(A) (A)--(F) (B)--(E) (C)--(D) (O) circle (.75);
\foreach \p/\l in {A/1,B/2,C/4,D/3,E/5,F/6,O/7}{\fill[white] (\p) circle (5pt); \draw[thick,linkviolet] (\p) circle (5pt); \node at (\p) {$\l$};}
\end{tikzpicture}
\qquad
\raisebox{1.25cm}{\begin{tabular}{|c|c|}\hline
point $a$&complex algebra $\mathbb R+\mathbb Re_a$\\ \hline
line $\{a,b,a+b\}$&quaternion algebra $Q$\\ \hline
complement of a line&section $Q^\perp$\\ \hline
\end{tabular}}
\end{center}
How much of $f$ do the $7$ averages determine?

\begin{samepage}
\begin{theoremB}
On the space $\mathcal H_{2t}$ of degree $2t$ harmonics the operator $A_Q$ has
$$\operatorname{rank}(A_Q|_{\mathcal H_{2t}})=\sum_{a=1}^{t+1}a^4,\qquad \operatorname{Spec}(A_Q|_{\mathcal H_{2t}})-\{0\}\subseteq\left\{\pm\frac1a:1\le a\le t+1\right\}$$
where $a$ ranges over integers. For the $7$ quaternion algebras $Q_1,\ldots,Q_7$ of the Fano lines the joint loss is
$$
\dim\bigcap_{j=1}^7\ker(A_{Q_j}|_{\mathcal H_n})=
\begin{cases}
0&n=2\\
35&n=4
\end{cases}
$$
so all harmonic quadratics are determined but some harmonic quartics are invisible.
\end{theoremB}
\end{samepage}

Helgason~\cite{helg} and Rubin~\cite{radon} study spherical Radon transforms using all great spheres of a given dimension. Rubin~\cite{rubin} also treats shifted sections. Here passing to the complementary sections simply multiplies the averages in degree $2t$ by $(-1)^t$. Can we recover the missing quartics by rotating one quaternion algebra under the octonion automorphism group $G_2$?

\begin{samepage}
\begin{theoremC}
The rotations of a single quaternionic section satisfy
$$\bigcap_{g\in G_2}\ker A_{gQ}=\{f\in L^2(S^7):f(-x)=-f(x)\text{ a.e.}\}$$
so their averages recover the even part $Ef(x)=(f(x)+f(-x))/2$. Applying the same measurements to $x_0f,\ldots,x_7f$ gives
$$f=Ef+\sum_{i=0}^7x_i E(x_i f)$$
in $L^2(S^7)$, where $x_0,\ldots,x_7$ are the real coordinates.
\end{theoremC}
\end{samepage}

How many sections do we need? In general position very few are enough, and the integral octonions of Coxeter~\cite{cox} provide exact averages.

\begin{samepage}
\begin{theoremD}
The least number $m_T$ of quaternionic sections determining all even harmonics through degree $2T$ satisfies
$$m_1=3,\qquad m_2=4,\qquad m_3=5,\qquad m_T\ge 8T/9$$
Almost all families of $m_T$ sections work. The $7$ Fano sections miss harmonics in every even degree from $4$ on.

There are $399$ quaternion subalgebras generated by imaginary units of the integral octonions and positive weights $w_j$ of sum one such that
$$\sum_{j=1}^{399}w_j\|A_{Q_j}f\|_2^2=\int_{G_2}\|A_{gQ}f\|_2^2\,dg$$
for all even $f$ of degree at most $4$. Any such design requires at least $53$ sections.
\end{theoremD}
\end{samepage}

More generally we can rotate the sphere of any subspace of dimension $k\le7$, not necessarily a subalgebra. The multiplier is again a scalar in each degree, and the loss is exactly $(k-1)/2$ derivatives.

The loss of $3/2$ derivatives in even inversion comes from the exact multiplier
$$\int_{G_2}\|A_{gQ}f\|_2^2\,dg=\frac{15}{(2t+1)(2t+3)(2t+5)}\,\|f\|_2^2\qquad(f\in\mathcal H_{2t})$$
with Haar probability $dg$. For quadratics, $3$ sections suffice for injectivity. To reproduce this mean square exactly one needs at least $7$. At equality we recover the Fano configuration with equal weights.

On arbitrary products modulo central signs we find the optimal number of bounded measurable weights. A tensor product of harmonics descends precisely when its degree parities give the trivial character on the sign subgroup.

The paper is organized as follows. Section 1 recovers the signs from the character spaces and their moments. Section 2 uses matrix tests with marked coordinates. Sections 3 and 4 recover the semigroup from phase circles without a marking, and Section 5 gives the finite cutoffs. Sections 6 and 7 compute the spectrum of one average and the common kernel for the Fano lines. Section 8 gives inversion by rotations. Sections 9 and 10 treat finite families and exact quartic designs. Section 11 recovers the odd part by weights and treats sign quotients. Section 12 describes the computational checks.

\medskip
\noindent{\em Acknowledgements.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Character spaces and signs}

Let $I$ be finite and nonempty, and $\varepsilon:I^3\to\{1,-1\}$ symmetric with value one on repetitions. Call a subset positive if all its triples are positive. Write $\mathcal F$ for the maximal positive subsets. The real Moufang presentation is
$$x_i=x_i^*,\qquad \sum_i x_i^2=1,\qquad x_i x_j x_k=\varepsilon_{ijk}x_k x_j x_i$$
for $i,j,k\in I$. For the constant sign $+1$ these are the half-commutation relations of \cite{BG}. For the complex presentation fix a numerical Arf semigroup $S$, a cofinite additive submonoid of $\mathbb N_0$ with $a+b-c\in S$ for $a,b,c\in S$, $a,b\ge c$. These semigroups arise from Arf's study of curve branches \cite{arf}. For the numerical formulation see Rosales, Garc\'ia-S\'anchez, Garc\'ia-Garc\'ia and Branco \cite{rl}. Put $G=\mathbb N_0- S$.

In the compact signed Arf algebra $B(S,\varepsilon)$ we have $\sum z_i z_i^*=\sum z_i^*z_i=1$. In a word a letter $z_i$ steps up, $z_i^*$ steps down, starting from zero. The height of a step is its lower endpoint. Match $2$ walks by a permutation preserving labels, directions and heights. Only inversions between steps whose height difference in absolute value belongs to $\{0\}\cup G$ are allowed. Such permutations preserve parities of positions, since the starting vertex of a step determines its time parity. Express the permutation by exchanging the $2$ ends of consecutive triples. Multiply the signs of the current triples along the way. Impose equality of the $2$ words up to this sign for every expression, including lifts of the identity. Use the universal $C^*$-completion in both presentations.

\begin{samepage}
\begin{lemma}\label{ss:chars} For $d=1,2$ the respective character spaces are
$$X_d=\bigcup_{F\in\mathcal F} S(E_F),\qquad E_F=\bigoplus_{i\in F}\mathbb R^d$$
with the complex coordinate identified with $2$ real coordinates. In particular $X_2$ is independent of $S$.
\end{lemma}
\end{samepage}

\begin{proof} The complex exchange with directions $+-+$ has all heights equal and gives $z_i z_j^* z_k=\varepsilon_{ijk} z_k z_j^* z_i$. At a scalar point this yields
$$(1-\varepsilon_{ijk})z_i\bar z_j z_k=0$$
and in the real case the same equation holds with $z_i=x_i$. Thus a scalar point has positive support. Conversely on a positive support every lifted sign is one. A word meeting a zero coordinate vanishes on both sides of any matching. The sphere equations supply precisely the unit norm. The continuous bijections given by coordinates are homeomorphisms by compactness.
\end{proof}

How can we recognize the individual spheres in this union? We use local homology at their intersections. This also lets us count labels with identical incidence.

\begin{samepage}
\begin{lemma}\label{ss:manifold}
Let $X=\bigcup_{i\in I} S(E_i)$ for a finite family of real subspaces of dimension at least $2$, none contained in another. Let $X_{\rm reg}$ be the locus of points with a Euclidean neighborhood. If $\dim E_i-\dim(E_i\cap E_j)\ge2$ for all $i\ne j$, then
$$\{\overline C:C\text{ a connected component of }X_{\rm reg}\}=\{S(E_i):i\in I\}$$
where closures are taken in $X$.
\end{lemma}
\end{samepage}

\begin{proof} A point on just one sphere has a Euclidean neighborhood. At a multiple point $x$ we claim
$$\dim H_*(X,X-\{x\};\mathbb F_2)\ge\#\{i:x\in S(E_i)\}\ge2$$
by independence of the local images of the mod $2$ fundamental classes of the incident spheres. Indeed, if a nonempty sum in one degree vanishes, exactness represents the corresponding global sum by a cycle in $X-\{x\}$. Its compact support misses a neighborhood of $x$. In that neighborhood choose a point of one summand sphere off all the others, possible since the intersections are proper subspaces. There the same class has nonzero local image by excision, a contradiction. At a Euclidean point the total local homology has dimension one.

On each sphere, its points off all other spheres form a connected dense set. For any $2$ such points $x,y$, choose a unit vector $z\in E_i$ outside their individual lines and outside every span of $E_i\cap E_j$ with either $x$ or $y$. These finitely many subspaces are proper by the codimension assumption. The short great-circle arcs joining $x,y$ to $z$ therefore avoid all the intersections. The resulting sets are disjoint and relatively open in the manifold locus, which proves the assertion.
\end{proof}

\begin{samepage}
\begin{theorem}\label{ss:top}
For a finite sign as above, $X_2(\varepsilon)$ and $X_2(\varepsilon')$ are homeomorphic exactly when there is a bijection $\sigma:I\to I'$ with
$$\varepsilon'_{\sigma(i)\sigma(j)\sigma(k)}=\varepsilon_{ijk}\qquad(i,j,k\in I)$$
so the topology recovers the sign up to permutation. The same holds for $X_1$ if each maximal positive set has size at least $2$ and $\#(F-F')\ge2$ for distinct maximal sets.
\end{theorem}
\end{samepage}

\begin{proof} The preceding lemma applies automatically in real block size $2$. It also applies under the stated real hypotheses. For each nonempty list $J$ of recovered facets let $b(J)$ count the labels common to these facets. For $b(J)>0$ we have
$$\bigcap_{F\in J}S(E_F)\simeq S^{d b(J)-1},\qquad b(J)=\#\bigcap_{F\in J}F$$
and for $b(J)=0$ the intersection is empty. Its dimension follows for instance from reduced homology. Hence we know $b(J)$. The number of labels with exact membership $J$ is
$$\sum_{K\supseteq J}(-1)^{\#K-\#J}b(K)$$
by inclusion-exclusion. Every label belongs to at least one facet. Introduce that many labels per pattern. $3$ labels have positive sign exactly when some facet contains them all, recovering the sign. Conversely permuting labels transports the arrangement.
\end{proof}

The incidence inversion is tested on $5$ labels by \texttt{check.py}.

The associator of a code loop gives a sign on triples of binary vectors. The code loops of Griess \cite{Griess} and the description by cubic forms due to Hsu \cite{Hsu} motivate the following choice of signs. Let $A$ be an alternating binary trilinear form on a finite space $V$ of positive dimension. Label by $V-\{0\}$ and use $\varepsilon_{abc}=(-1)^{A(a,b,c)}$.

\begin{samepage}
\begin{theorem}\label{ss:binary}
For $d=1,2$ a homeomorphism $X_d(A)\simeq X_d(A')$ implies $\dim V=\dim V'$ and
$$A(a,b,c)=A'(Ta,Tb,Tc)\qquad(a,b,c\in V)$$
for a linear isomorphism $T:V\to V'$. In particular the real Moufang sphere algebras are isomorphic as unital $C^*$-algebras exactly when their forms are linearly equivalent.
\end{theorem}
\end{samepage}

\begin{proof} A positive set spans a subspace on which $A$ vanishes. Thus facets are the punctured maximal isotropic subspaces. If $\dim V\ge2$, each has vector dimension at least $2$. A proper intersection with a subspace of dimension $m$ removes at least $2^{m-1}$ labels from that subspace. The real hypotheses of Theorem~\ref{ss:top} hold. The real one-dimensional input has $2$ isolated points, readily distinguished.

Recover $\#V$ by adjoining zero, with every triple containing it assigned value zero in the exponent. For $A_a=A(a,-,-)$ and $R=\operatorname{rad}A$, we have
$$A_a=A_b\quad\Longleftrightarrow\quad a+b\in R,\qquad A_a+A_b=A_{a+b}$$
so the induced form on the contraction classes has zero radical. Their addition is intrinsic since each sum singles out a unique class. The number of elements in a class gives $\#R$. Lift the recovered quotient by any vector space complement and adjoin a radical of the recovered size. A unital $C^*$-isomorphism induces a homeomorphism of characters, while a linear equivalence of forms permutes the generators.
\end{proof}

\begin{samepage}
\begin{proposition}\label{ss:mom}
On either embedded character locus $X$ take a finite positive measure $\mu$ of full support. Its real moment tensor of order $6$ determines $X$ by
$$X=\big\{x:\|x\|=1,\ p(x)=0\text{ whenever }\int |p|^2\,d\mu=0\big\}$$
where the condition is imposed for every homogeneous cubic $p$ in real coordinates. For the complex locus it suffices to use the self-adjoint moment matrix on holomorphic cubics.
\end{proposition}
\end{samepage}

\begin{proof} Since $|p|^2$ has degree $6$, the tensor gives its integral. For each homogeneous cubic $p$ we have
$$\int |p|^2\,d\mu=0\quad\Longleftrightarrow\quad p|_X=0$$
by continuity and full support. The common zeros on the unit sphere equal the locus, since the coordinate products $z_i z_j z_k$ of all negative triples vanish there and exclude every other unit point. In the real-coordinate complex model their real and imaginary parts suffice. In the complex moment model use the complex products themselves.
\end{proof}

This observation concerns a measure in specified coordinates. It can be used with a positive mixture of uniform section measures. The topological result does not require a measure.

\begin{samepage}
\begin{proposition}\label{ss:sharp-mom}
For coordinate support loci obtained by forbidding arbitrary $k$-subsets of $N\ge k$ coordinates, $k\ge2$, order $2k$ is optimal in both the real and complex cases. In fact there exist positive full-support measures $\mu,\nu$ on different loci with
$$\int p\,d\mu=\int p\,d\nu\qquad(\deg p\le2k-1)$$
for every polynomial in real coordinates, whereas moments of order $2k$ determine the locus.
\end{proposition}
\end{samepage}

\begin{proof} The degree $k$ coordinate products give sufficiency by the preceding argument. For necessity compare the full sphere and the locus forbidding one $k$-subset. Average measures by independent coordinate signs or phases. The remaining moments through $2k-1$ reduce to moments of degree at most $k-1$ in $t_i=|z_i|^2$ on the simplex $\sum t_i=1$. Consider the vector of all these monomials. Its evaluations on the common faces supported on at most $k-1$ labels have the same affine span as on the full simplex. Indeed subtract the constant in any affine relation and homogenize to degree $k-1$ using $\sum t_i$. Vanishing on those faces implies vanishing on their positive cones by homogeneity. Every monomial occurs on one of the cones, so every coefficient vanishes.

Choose $u$ in the relative interior of the convex hull of the common evaluations. On either locus take an invariant full-support probability measure with moment vector $v$, for example a positive mixture of uniform measures on its maximal coordinate spheres. Write
$$u=(1-\delta)w+\delta v,\qquad w=\frac{u-\delta v}{1-\delta}$$
where $w$ is still in the common hull for sufficiently small $\delta>0$. Realize $w$ by a finite mixture of signed or phase orbits and mix in the chosen measure with weight $\delta$. The $2$ resulting full-support measures have the same moments through order $2k-1$. For the binary trilinear example one may likewise compare the zero form and the volume on a space of dimension $3$, since all the common faces used above still occur.
\end{proof}

\section{Matrix tests and marked coordinates}

Every $2$-coordinate section of the complex sphere is ordinary. We use the $2$-letter points from \cite{arf0}. For a unitary $U$ and a projection $P$ on a finite-dimensional space put
$$z_1=U/\sqrt2,\qquad z_2=(2P-1)U/\sqrt2$$
A gap is visible without resolving general singular matrix points.

\begin{samepage}
\begin{lemma}\label{ss:test}
The matrices $z_1,z_2$ give an ordinary Arf point if and only if
$$[P,U^d P U^{-d}]=0\qquad(d\in G)$$
where $G=\mathbb N_0-S$ is the gap set.
\end{lemma}
\end{samepage}

\begin{proof} Write $R=2P-1$. Moving the shift to the right gives, up to the common normalization and final shift, a factor $U^h R U^{-h}$ for every visit of label $2$ at height $h$ in either direction. The asserted commutations suffice by sorting the matching.

For necessity we construct a matching using $2$ colors. On $0,\ldots,d$ join heights at positive distances in $S$. If $d$ is a gap the endpoints are disconnected. Indeed take a shortest connecting path. Consecutive steps of the same sign combine, and in an alternating path of at least $3$ edges a minimum step length can be chosen in the interior since the path stays in the interval. The adjacent lengths $a,c,b$ with $c$ minimal collapse to $a+b-c\in S$ by the Arf rule. $2$ alternating steps cannot connect the endpoints. Color each component red or blue with $0$ red and $d$ blue.

Start at cut $1$. Take an excursion $X$ down and up across height zero, an ascending interior path $W$ to cut $d$, and an excursion $Y$ up and down across height $d$. Use label $2$ once on each excursion and label one elsewhere. We may compare $XWY$ with $WYW^*XW$ after padding each by unmarked excursions. Here star means reversal of all steps. Write $W=A_1B_1\ldots A_sB_s$ in alternating red and blue runs allowing empty outside runs. For each cut after $A_i$, prepend to the first word a trip along the corresponding prefix of $W$ and back, and append a trip backward over the suffix and forward again. Concatenate the prefix trips in increasing $i$, and likewise the suffix trips. On the second word use cuts after $B_i$ for $i<s$ instead. If $W$ is empty no padding is needed.

Deleting blue steps, the final red prefix trip of the first word matches $WYW^*$ of the second, with the other red prefix trips unchanged. The red suffix trips agree after omitting an empty one. Deleting red steps, the first blue suffix trip of the first word matches $W^*XW$ of the second, the initial blue prefix trip being empty. The remaining projected lists agree in order. Thus the padded walks match with inversions only across colors, hence at gaps. Translating the starting cut to zero translates both marked heights equally. The $2$ marked factors occur in opposite order. Cancelling the common shift and scalar and translating back gives
$$[R,U^d R U^{-d}]=4[P,U^d P U^{-d}]=0$$
which is the required test.
\end{proof}

\begin{samepage}
\begin{theorem}\label{ss:norm}
For $d\ge1$ the ordinary $2$-letter points above satisfy
$$
\sup_{P,U}\|[P,U^d P U^{-d}]\|=
\begin{cases}
0&d\in G\\
1/2&d\in S
\end{cases}
$$
where the supremum is over all finite dimensions. For $d\in S$ it is attained with $P$ of rank one in dimension $2d$. This dimension is optimal in the worst case even if the rank is unrestricted.
\end{theorem}
\end{samepage}

\begin{proof} For projections $P,Q$ the commutator norm is the norm of the off-diagonal block of $Q$ relative to $P$. As $0\le PQP\le I$, we get
$$\|[P,Q]\|^2=\|PQP-(PQP)^2\|\le\max_{0\le t\le1}t(1-t)=\frac14$$
for all such projections. The gap case follows from Lemma~\ref{ss:test}.

For $d\in S$ take $d$ copies of $\mathbb C^2$ with a cyclic shift $U$ applying the plane rotation by $\pi/4$ on the last transition only. Project onto the first coordinate of the initial block. Every gap translates this line into a different block, since positive multiples of $d$ belong to $S$. At distance $d$ the overlap is $1/\sqrt2$, giving equality. This argument also works for an infinite gap set whenever the point is defined by the indicated commutation tests. For finite gaps a second witness is the ordinary cyclic shift of size $2d+1+\max(G\cup\{d\})$ with unit vector $e_0/2+e_d/\sqrt2+e_{2d}/2$. There is no wraparound at gap distances.

For sharpness take $S=\{0,d\}\cup[2d,\infty)$ in $\{0,1,2,\ldots\}$. This is Arf since $a+b-c$ for $a\ge b\ge c$ in $S$ is at least $a$, and below $2d$ only $0,d$ need checking. Write $P_i=U^i P U^{-i}$. If $[P_0,P_d]\ne0$, every pair $(P_i,P_{i+d})$ for $0\le i<d$ fails to commute. Different pairs commute entrywise since all cross-distances are gaps. Decompose the algebra generated by the pairs into irreducible summands, counting multiplicities. On each summand each pair generates a unital matrix factor, since its center commutes with all generators. Their tensor product maps faithfully onto the generated algebra on that summand by simplicity. If $b$ pairs there are noncommuting, the dimension is at least $2^b\ge2b$. If $b_\alpha$ counts the noncommuting pairs on the summand $H_\alpha$, then
$$\dim H=\sum_\alpha\dim H_\alpha\ge\sum_\alpha 2^{b_\alpha}\ge2\sum_\alpha b_\alpha\ge2d$$
since each pair must be witnessed somewhere. In particular $S$ and $\{0\}\cup[2d,\infty)$ have identical such point tests below size $2d$.
\end{proof}

The programs \texttt{check.py} and \texttt{extremal.py} test the $2$ constructions and the distance conditions in small sizes. The lower bound refers specifically to the $2$-letter model.

To use this test without choosing a basis, retain the coordinate space $E=\operatorname{span}_{\mathbb C}\{z_i:i\in I\}$. An isomorphism of such pairs is a unital $*$-isomorphism carrying the indicated subspace onto its counterpart.

\begin{samepage}
\begin{theorem}\label{ss:classified}
For at least $2$ coordinates we have
$$(B(S,\varepsilon),E)\simeq(B(S',\varepsilon'),E')\quad\Longleftrightarrow\quad S=S'\ \text{ and }\ \varepsilon\sim\varepsilon'$$
where $\varepsilon\sim\varepsilon'$ means equality up to permutation of the labels.
\end{theorem}
\end{samepage}

\begin{proof} The coordinates are linearly independent by the axial characters. An isomorphism induces an invertible linear map between coordinate value spaces, carrying the character sets onto one another. For this map $T$, each pair of coordinates supports the entire complex unit sphere, so
$$\|T(ae_i+be_j)\|^2=|a|^2+|b|^2\qquad(i\ne j,\ a,b\in\mathbb C)$$
by homogeneity. Polarization gives unitarity. It carries maximal complex linear spaces in the cone onto one another. These are precisely the facet spaces, since a complex vector space is never a finite union of proper subspaces.

Choose a $2$-plane in one facet. Impose that the column of generators belongs to this plane, meaning that all linear functionals vanishing on the plane kill the column. First imposing the facet gives the ordinary sphere on that facet. Indeed all surviving signs equal one, and every discarded label occurs on both sides of a matching. Every unitary change of ordinary coordinates preserves the presentation, by expanding both sides multilinearly and matching each coefficient with its corresponding occurrence, conjugating on reverse steps. Thus in an orthonormal basis the further quotient is exactly the ordinary $2$-coordinate sphere. The isomorphism descends on the $2$ selected planes, where the unitary change of basis can be undone. Theorem~\ref{ss:norm} now identifies the same positive integers in both semigroups. The sign is recovered by Theorem~\ref{ss:top}. Conversely the specified permutation preserves every defining relation.
\end{proof}

With one coordinate the generator is simply unitary. The semigroup then disappears. For general $I$ the unmarked character space forgets $S$ even when the coordinate span together with the algebra recovers it.

\section{Phase circles and regular polygons}

We now discard the coordinate space $E$. Can we still recognize the gaps? For any unital $C^*$-algebra $B$ let $\operatorname{Irr}_n(B)$ be the irreducible unital $*$-representations into $M_n(\mathbb C)$. For $n\ge2$ put
$$\mathcal L_n(B)=\{(p_1,\ldots,p_n):\operatorname{diag}(p_1,\ldots,p_n)\in\overline{\operatorname{Irr}_n(B)}\}$$
where the $p_j$ are characters and the closure is in the point-norm topology. This is a closed relation, invariant under isomorphisms. For our finite presentations one can test convergence on the generators, by density and contractivity. The relations are unchanged by taking the quotient by the intersection of the kernels of all finite-dimensional representations.

\begin{samepage}
\begin{lemma}\label{ss:phase}
Suppose $\#I\ge2$. For $p\in X_2$ let $K(p)$ consist of $p$ and all characters occurring with $p$ in some $\mathcal L_n$. Write $K_0(p)$ for its connected component through $p$. Then
$$G\ne\emptyset\ \Longrightarrow\ K_0(p)=\mathbb T p,\qquad G=\emptyset\ \Longrightarrow\ \bigcup_{F:\,p\in S(E_F)}S(E_F)\subseteq K_0(p)$$
so the $2$ cases are intrinsically distinguishable.
\end{lemma}
\end{samepage}

\begin{proof} A nonempty gap set contains $1$. Write $A=(z_i z_j^*)^2$ and $B'=(z_j^* z_i)^2$. We have
$$Az_r=z_r B',\qquad z_r^*A=B'z_r^*$$
by applying the alternating cubic twice and taking adjoints with $i,j$ exchanged. Both $A,B'$ are normal. Indeed $z_i z_j^*$ is normal since the products with its adjoint in either order reduce to $z_i z_i^*z_j z_j^*=z_j z_j^*z_i z_i^*$ by the alternating cubics on repetitions. The same holds in reverse orientation. The $2$ excursions $+-$ and $-+$ can be interchanged since one is a gap. Their products commute up to a scalar sign, so $A$ and $B'$ commute.

At a diagonal sum both $A,B'$ equal the same diagonal matrix with entries $(p_i\bar p_j)^2$ evaluated at the characters. If this matrix is nonscalar, take in nearby representations the spectral projections of $A,B'$ for a small disc isolating one value. They commute, are nontrivial, and converge to the same projection, hence coincide since distinct commuting projections are at distance one. Their common value commutes with all $z_r$ by intertwining, contradicting irreducibility. Thus all squared entries coincide. Fixing any nonzero coordinate of $p$ now places $K(p)$ in finitely many phase circles obtained by changing individual signs. Distinct such circles are disjoint.

To recover the entire phase circle choose distinct phases $\lambda_j$ including any $2$ prescribed distinct ones, with weights satisfying
$$w_j>0,\qquad\sum_j w_j=1,\qquad \sum_j w_j\lambda_j^g=0\quad(g\in G)$$
so the weighted moments vanish at every gap. The union of $2$ rotated regular polygons of the same order $1+\max(G\cup\{0\})$ suffices, combining coincidences. Put $U=\operatorname{diag}(\lambda_j)$ and let $P$ project onto $(\sqrt{w_j})_j$. In a facet through $p$ take unit vectors $v\to p$ not proportional to $p$. Set
$$z_i=(p_i(1-P)+v_iP)U$$
The sphere sums hold. Translating the label matrices through the shift shows all matchings hold, since $P$ and its translates at gap distances are orthogonal. Only the positive facet is used. Linear combinations recover $U$ and $PU$. The simple spectrum of $U$ and the nonzero entries of $P$ give irreducibility. This realizes the desired limit on the phase circle.

When $G$ is empty take any $2$ nonproportional points $p,q$ in a common facet and put $z_i=\operatorname{diag}(p_i,q_i)U$ with $2$-dimensional unitaries $U$ having no zero entries and tending to the identity. Only same-height commutations are required. The generated algebra contains $U$ and both coordinate projections, giving irreducibility. Proportional points follow by closure. Each facet has at least $2$ labels, so in this case the component contains a relatively open patch of dimension at least $3$, which a circle cannot contain.
\end{proof}

\begin{samepage}
\begin{lemma}\label{ss:polar}
Suppose $p$ lies on just one facet sphere. Near a diagonal sum of characters $\lambda_j p$, every matrix point vanishes off that facet. After a unitary coordinate change in the facet sending $p$ to the first basis vector we have
$$z_i=a_iU,\qquad [D,U^g D U^{-g}]=0\quad(g\in G),\qquad D=C^*(1,a_i:i\in I)$$
where the $a_i$ are commuting normal matrices and $U$ is unitary near $\operatorname{diag}(\lambda_j)$.
\end{lemma}
\end{samepage}

\begin{proof} For a label $c$ outside the facet there are $i,j$ in the support of $p$ with $\varepsilon_{ijc}=-1$, since otherwise that support together with $c$ would lie in another facet. The relation is $T(z_c)=0$, where
$$T(X)=z_i z_j^*X+Xz_j^*z_i,\qquad T_{\rm diagonal}(X)=2p_i\bar p_j X$$
at the prescribed limit. Since $p_i\bar p_j\ne0$, the map remains invertible nearby. Thus $z_c=0$. Use the ordinary unitary coordinate change of Theorem~\ref{ss:classified}. Write $z_1=a_1U$ by polar decomposition with $a_1>0$, and set $a_i=z_i U^*$. The alternating cubic first gives $[a_1^2,a_i]=0$. Using the first label in the middle and last slots respectively now gives $[a_i,a_j]=[a_i,a_j^*]=0$.

In a matched pair one can replace corresponding letters $z_1$ by $U$ and reverse letters by $U^*$. Indeed approximate $(z_1 z_1^*)^{-1/2}z_1$ by polynomials times $z_1$ and use adjoints on reverse steps. Each expanded step stays at the same edge height and has odd length and unchanged endpoints. Expand matched steps with the same power on both sides. Pair the letters within each substituted block in order. Any new inversion comes from $2$ blocks already inverted and has the old height difference. All labels remain in the positive facet, so no sign occurs. Apply the $2$-color walks of Lemma~\ref{ss:test} with every unmarked step replaced in this fashion. On each excursion retain just one forward or reverse label, arbitrarily chosen. Moving the shifts to the right gives the $2$ arbitrary coefficients or adjoints at heights separated by $g$, in opposite orders. This proves the commutations.
\end{proof}

For a phase circle through such a $p$, let $L_n\subset\mathbb T^n$ describe $\mathcal L_n$ on that circle using $\lambda\to\lambda p$. Write $\mu_d$ for the $d$th roots of unity. We can read the semigroup from regular polygons on this circle.

\begin{samepage}
\begin{theorem}\label{ss:polygon}
For each $d\ge1$ we have
$$d\in S\quad\Longleftrightarrow\quad \forall V\supseteq\mu_d\ \exists n\ge2:\ \operatorname{int}_{\mathbb T^n}(V^n\cap L_n)\ne\emptyset$$
where $V$ runs through open neighborhoods of the $d$th roots of unity.
\end{theorem}
\end{samepage}

\begin{proof} For $d\in G$ choose $V$ such that $\operatorname{Re}(\lambda^d)>1/2$ there. Near a list in $V^n$ the matrix points of Lemma~\ref{ss:polar} have $U^d$ with positive real part. For each projection $P$ in the coefficient algebra, $P$ commutes with $U^d P U^{-d}$. The compression of $U^d$ to the range of $P$ has positive real part and hence is invertible there. Thus the compression of the second projection to $P$ is invertible, forcing equality of the projections by commutation and equal rank. Thus $U^d$ commutes with the coefficients and with $U$, hence is scalar by irreducibility. In the limit
$$L_n\cap V^n\subseteq\{(\lambda_1,\ldots,\lambda_n):\lambda_1^d=\ldots=\lambda_n^d\}$$
which has empty interior.

For $d\in S$ no gap is a multiple of $d$. If there are gaps, take the real and imaginary parts of $(\lambda^g)_{g\in G}$ as coordinates of a curve in $\mathbb R^{2\#G}$. Write $F=\max G$ and choose the least positive multiple $n$ of $d$ exceeding $2F$. In $V$ take $n/d$ disjoint small rotations of $\mu_d$. Writing $\lambda_1,\ldots,\lambda_n$ for these points, we have
$$\frac1n\sum_{j=1}^n\lambda_j^g=0\qquad(g\in G)$$
by summing over each polygon separately. Thus their uniform measure has barycenter zero on the curve. The origin is interior to the convex hull of their images. Otherwise a nonzero real linear functional $\ell$ with $\ell\ge 0$ there would give a nonzero trigonometric polynomial of degree at most $F$ vanishing at $n>2F$ points. Multiplication by $\lambda^F$ makes this impossible by polynomial root counting. Interior persists under small perturbations of the phases. It gives strictly positive weights on all chosen points by first allotting a sufficiently small equal mass to each. The rank-one construction of Lemma~\ref{ss:phase} now gives an open set of lists in $L_n$. With no gaps any $2$ distinct phases work directly.
\end{proof}

The use of regular polygons requires care. An abstract isomorphism need not act by a rotation on the phase circle.

\begin{samepage}
\begin{lemma}\label{ss:circle}
Let $H$ be a closed subgroup of $\operatorname{Homeo}^+(\mathbb T)$ containing the rotations. For any transitive circle subgroups $C_1,C_2\le H$ we have
$$hC_1 h^{-1}=C_2$$
for some $h\in H$.
\end{lemma}
\end{samepage}

\begin{proof} The group is transitive and contains a nonconstant continuous path by the inclusion of the usual rotations. Use the uniform topology on circle homeomorphisms. By Giblin and Markovic \cite[Theorem 1.2]{gm}, after conjugacy the group is the rotations, a finite cyclic lift of the orientation-preserving homeomorphism group, or a finite cyclic lift of $\mathrm{PSL}_2(\mathbb R)$, including degree one. In a lift of degree $k$, a transitive circle commutes with the deck rotations. It is conjugate to rotations by the orbit map, since a stabilizer in a transitive abelian group acts trivially everywhere. Its centralizer is itself, as for rotations. Thus it contains the deck group and is the full lift of its projected circle.

Downstairs every transitive circle in the homeomorphism group is conjugate to rotations by the same orbit argument, choosing the positive orientation. In the projective case the preimage of the projected compact circle in $\mathrm{SL}_2(\mathbb R)$ is compact. For this compact preimage $K$ take
$$D=\int_K g^{\mathsf t}g\,dg,\qquad h^{\mathsf t}Dh=D\quad(h\in K)$$
by invariance of Haar probability. This positive definite form conjugates $K$ into the rotations, using a determinant-one change of basis after rescaling. The projected circle then equals the entire rotation group. Lift the conjugacies to the given cyclic cover. The pure rotation case is immediate.
\end{proof}

\section{Classification without coordinates}

The diagonal limits identify the phase circles. On each circle the rotations give a way to place the regular polygons, but a homeomorphism of character spaces can change this parametrization. Lemma~\ref{ss:circle} lets us correct it while preserving the limit relations.

\begin{samepage}
\begin{theorem}\label{ss:unmarked}
For at least $2$ labels put $B=B(S,\varepsilon)$ and $B'=B(S',\varepsilon')$. Then
$$B\simeq B'\quad\Longleftrightarrow\quad B_{\rm fd}\simeq B'_{\rm fd}\quad\Longleftrightarrow\quad S=S'\ \text{ and }\ \varepsilon\sim\varepsilon'$$
where $B_{\rm fd}$ denotes the quotient by the intersection of the kernels of all finite-dimensional representations. Both isomorphisms are unmarked unital $C^*$-isomorphisms.
\end{theorem}
\end{samepage}

\begin{proof} Theorem~\ref{ss:top} recovers the sign. Lemma~\ref{ss:phase} detects the empty gap set. Otherwise choose a character on just one facet, an intrinsic condition by Lemma~\ref{ss:manifold}. An isomorphism identifies its phase circle with such a circle in the other space and transports all the closed relations $L_n$ by a homeomorphism $h$ of circles. Both families of relations are rotation invariant by the gauge action $z_i\to\lambda z_i$. In the closed group of orientation-preserving homeomorphisms preserving all the target relations in both directions, the rotations and their conjugate by $h$ are transitive circle subgroups. By Lemma~\ref{ss:circle} we may postcompose $h$ by a symmetry of the relations so that it normalizes the rotations. The adjusted homeomorphism has the form
$$h(\lambda)=\omega\lambda\quad\text{or}\quad h(\lambda)=\omega\bar\lambda\qquad(\omega\in\mathbb T)$$
since a continuous automorphism of the circle is identity or inversion. Thus the property in Theorem~\ref{ss:polygon} agrees on every regular polygon in the $2$ systems. This recovers $S$. Conversely a relabeling gives the required isomorphisms. This identifies the isomorphism classes of the indicated quotients. The classification makes no assumption on residual finite dimensionality.
\end{proof}

The same classification holds for $B$ and $B_{\rm fd}$. When is the quotient map itself injective?

\begin{samepage}
\begin{theorem}\label{ss:rfd}
For at least $2$ labels put $m=\min(S-\{0\})$. Then
$$B(S,\varepsilon)\to B(S,\varepsilon)_{\rm fd}\ \text{ is injective}\quad\Longleftrightarrow\quad m+1\in S$$
so residual finite dimensionality depends only on the semigroup.
\end{theorem}
\end{samepage}

\begin{proof} To reduce this to the ordinary sphere we first determine which coordinates can survive together. Put
$$q(i,j,k,l)=\varepsilon_{ijk}\varepsilon_{ijl}\varepsilon_{ikl}\varepsilon_{jkl}$$
and call $T\subset I$ admissible if $q=1$ on $T^4$. Let $B[T]$ be the section obtained by setting all other coordinates to zero. Its relations are exactly the signed presentation on $T$ since every matching preserves labels.

If $2$ odd and $2$ even positions of a word carry labels giving $q=-1$, the word is zero. Move the occurrences to the first $4$ slots by exchanges within each parity. The exchanges of slots $1,3$ and $2,4$ in either order have the same permutation and their sign ratio is $q$. Follow one order and reverse the other, then undo the initial moves. This is a lift of the identity with sign $-1$, independently of the directions. For a word $w$ with inadmissible support the test applies to $ww^*$, so $w=0$ in the compact algebra. In an irreducible representation any $2$ nonzero image operators $A,B$ can be joined by a word $v$ with $AvB\ne0$, by cyclicity of any nonzero vector in the range of $B$ and density of polynomials. Repeating this argument shows that the surviving coordinates have admissible support. Hence the product of restrictions to the maximal admissible sets is injective.

On a nonempty admissible $T$ fix $p\in T$ and set $b_{ij}=\varepsilon_{ipj}$. Then $\varepsilon_{ijk}=b_{ij}b_{ik}b_{jk}$. Choose self-adjoint matrix involutions $\Gamma_i$ with $\Gamma_i\Gamma_j=b_{ij}\Gamma_j\Gamma_i$. For instance order $T$ and on the basis indexed by $x\in\mathbb F_2^T$ put
$$\Gamma_i e_x=\Big(\prod_{j<i}b_{ij}^{x_j}\Big)e_{x+e_i}$$
where $e_i$ in the subscript denotes a binary unit vector. Sending $z_i$ to $u_i\otimes\Gamma_i$ for ordinary coordinates $u_i$ respects both sphere sums, and every triple exchange in a lift costs precisely the prescribed sign. The reverse substitution uses $\bar\Gamma_i$. In the composite the matrix pairs $\bar\Gamma_i\otimes\Gamma_i$ fix the normalized vector proportional to $\sum_x e_x\otimes e_x$. Compression recovers every polynomial, hence the map is injective. If $m+1\in S$, the ordinary algebras are separated by finite dimensional $*$-representations by \cite[Theorem 8.4]{arf0}, trivially also for a singleton. The same follows for matrix amplifications, finite products and subalgebras, proving sufficiency.

Conversely take $m+1\notin S$ and fix distinct labels $1,2$. Set
$$f=z_1z_1^*,\qquad \Phi(b)=\sum_i z_i b z_i^*,\qquad \Psi(b)=\sum_i z_i^*b z_i$$
Use $f_h=\Phi^h(f)$ for $0\le h<m$ and $f_h=\Psi^{-h}(f)$ for $-m\le h<0$. In each of the preceding section embeddings these are the ordinary height operators tensored with the identity, by induction using $\Gamma_i^2=1$, or zero if label $1$ is absent. Thus the unitaries $\exp(2\pi\mathrm i f_h)$ commute at gap distances by \cite[Proposition 8.3]{arf0}. Restriction to the ordinary section on $\{1,2\}$ realizes the full universal algebra with just these commutations by that same proposition. Consequently this universal algebra embeds in $B(S,\varepsilon)$, since the composite onto its ordinary copy is faithful. On the heights $-m,0$ and $1-m,1$ each pair is free and the pairs commute, as $1,m-1,m+1$ are gaps. Setting all other unitaries to one is a retraction. This gives the copy of $C^*(F_2\times F_2)$ which fails residual finite dimensionality in the proof of \cite[Theorem 8.4]{arf0}, proving necessity.
\end{proof}

The classification also survives a product with a manifold. The point is that the matrix limits remain in a single fiber, even when the homeomorphism of character spaces is free to move the base points.

\begin{samepage}
\begin{corollary}\label{ss:stabilized}
Let $M,M'$ be nonempty compact connected manifolds without boundary of the same dimension. For $B,B'$ as in Theorem~\ref{ss:unmarked} we have
$$C(M,B)\simeq C(M',B')\quad\Longrightarrow\quad S=S'\ \text{ and }\ \varepsilon\sim\varepsilon'$$
and the implication still holds with $B_{\rm fd},B'_{\rm fd}$ as value algebras.
\end{corollary}
\end{samepage}

\begin{proof} The character space is the product with the manifold. In a chart of dimension $a$ of the manifold factor, excision and the relative product formula over $\mathbb F_2$ shift local homology by $a$. Indeed the complement of a product point is the union of the $2$ open products obtained by deleting either coordinate point, and the local Euclidean pair has one generator in degree $a$. Thus the multiple points of Lemma~\ref{ss:manifold} remain singular and the single-incidence points have product charts. Connectedness of the manifold recovers exactly the facet products as closures of components. For a nonempty intersection we have
$$\dim\left(M\times\bigcap_{F\in J} S(E_F)\right)=a+2b(J)-1$$
for the local dimension. Subtracting $a$ recovers the counts of Theorem~\ref{ss:top}. Every finite-dimensional irreducible representation restricts to a scalar character on the central continuous scalar functions, so factors through evaluation at one point. Indeed functions vanishing at that point can be uniformly approximated by multiplying them by scalar cutoffs vanishing there. In a diagonal limit the base evaluations must still agree, since scalar matrices form a closed set. Conversely a limiting list over the value algebra is realized in each fixed fiber. Thus the co-occurrence relation is fiberwise, and the argument of Theorem~\ref{ss:unmarked} applies using the intrinsic single-facet points and their phase circles. No identification of the entire fibers by the isomorphism is required.
\end{proof}

\section{Finite cutoffs for the gaps}

How many of the relations $\mathcal L_n$ do we actually need? We can bound the matrix sizes in terms of the number of gaps, even if the gaps themselves are unknown.

\begin{samepage}
\begin{theorem}\label{ss:finite}
Suppose both numerical semigroups have at most $B\ge1$ gaps and both label sets have at least $2$ elements. The data
$$\big(X_2,\mathcal L_2,\mathcal L_3,\ldots,\mathcal L_{2B+1}\big)$$
up to a homeomorphism preserving the relations in both directions determine $S$ and $\varepsilon$ up to relabeling as in Theorem~\ref{ss:unmarked}.
\end{theorem}
\end{samepage}

\begin{proof} Put $g=\#G>0$ first. In the positive part of Theorem~\ref{ss:polygon} perturb the phases slightly in $V$ so that zero remains interior to the hull and any at most $2g$ curve vectors are linearly independent. Indeed the curve spans on every open arc by uniqueness of trigonometric polynomials. Each proper linear subspace meets it at finitely many points. Choose the phases successively avoiding the finitely many spans of fewer than $2g$ preceding vectors. Choose a minimal subset whose convex hull contains zero. Its coefficients are strictly positive and it is affinely independent, since an affine dependence allows a weight to be reduced to zero. Thus the number $n$ of vertices satisfies
$$2g<n\le 2g+1\le 2B+1$$
by linear independence of the smaller sets and affine independence in $\mathbb R^{2g}$. The positive simplex coordinates persist on an open neighborhood. The rank-one construction thus proves the polygon criterion already at size $2g+1$, for every $d\in S$.

To find the circle with the truncated relations, take the equivalence relation generated by co-occurrence at these sizes. By the first part of Lemma~\ref{ss:phase}, each equivalence class lies in a finite union of disjoint phase circles obtained by sign changes. On the other hand take $d>\max G$ in the simplex construction. The possible ratios of $2$ phases contain an open arc, independently of the point in a given facet. By rotation invariance, chains realize the subgroup generated by this arc, which is all of $\mathbb T$ since it contains a neighborhood of one. The connected component of the class through $p$ is therefore exactly $\mathbb T p$. If $G$ is empty, size $2$ already gives an entire facet sphere through $p$ in the component. This distinguishes the empty case. The proof of Theorem~\ref{ss:unmarked} now applies to the finite list of relations and its closed symmetry group. In particular we need not assume the $2$ gap counts coincide.
\end{proof}

\begin{samepage}
\begin{proposition}\label{ss:lower}
For $F\ge2$ there are distinct numerical Arf semigroups, all of whose gaps are at most $F$, with identical unsigned character spaces and relations $\mathcal L_2,\ldots,\mathcal L_F$. Hence
$$F+1\le n_{\min}(F)\le 2F+1$$
where $n_{\min}(F)$ is the worst necessary cutoff under this gap bound.
\end{proposition}
\end{samepage}

\begin{proof} Take the $2$ ordinary semigroups $\{0\}\cup[F,\infty)$ and $\{0\}\cup[F+1,\infty)$ on the same unsigned sphere with at least $2$ coordinates. Fix $2\le n\le F$. In either case we claim
$$\mathcal L_n=\{(\lambda_1p,\ldots,\lambda_np): p\in X_2,\ \{\lambda_1,\ldots,\lambda_n\}=\mu_n\}$$
so the lists are precisely the regular $n$-gons on individual phase circles in any order.

Indeed at a diagonal sum of characters choose a unitary coordinate change so the first coordinate is nonzero on every term, by avoiding finitely many hyperplanes. Near this sum it is invertible. The polar argument of Lemma~\ref{ss:polar} on the entire positive facet needs only this invertibility to give $z_i=a_iU$ with abelian coefficient algebra $D=C^*(1,a_i)$ commuting with its translates at distances $1,\ldots,n-1$. For an irreducible point $D$ is nonscalar. Let $D_j$ be generated by the first $j$ translates, starting with $D$. Up to $j=n$ these are abelian and have dimensions between $2$ and $n$. Some $D_j=D_{j+1}$, so $UD_jU^*=D_j$ by dimension. The unitary permutes the minimal projections transitively by irreducibility. Their ranks are one, since propagating a single eigenvector of the return power of $U$ around this cycle gives an invariant subspace for all generators and their adjoints.

Thus in a suitable basis all coordinates are diagonal matrices followed by the same cyclic permutation, with phases absorbed into the diagonal factors. Each row of coefficients across the labels has norm one. By compactness this description persists at the limit, up to unitary conjugacy. Commutation at the limit forces every $2$ consecutive coefficient rows to be proportional, by the vanishing of all their $2$ by $2$ minors. The list is consequently a common unit vector times a cyclic unitary with unimodular weights, whose spectrum is a rotated regular $n$-gon.

Conversely take the cyclic permutation with diagonal coefficient rows tending to the same prescribed unit vector, kept pairwise nonproportional. All translates of all coefficients commute. The products $z_i z_j^*$ separate the diagonal sites, and the nonzero rows then give every cyclic matrix edge, proving irreducibility. Diagonalizing the limiting shift gives the required list. Finally the upper bound follows from Theorem~\ref{ss:finite} with $B=F$.
\end{proof}

For ordinary spheres, $\varepsilon=1$, write $n_{\rm ord}(F)$ for the worst cutoff under the same gap bound. The previous proof gives $F+1\le n_{\rm ord}(F)\le 2F+1$, and for small gaps the lower bound is the exact answer.

\begin{samepage}
\begin{proposition}\label{ss:small}
For all signs and at least $2$ labels the worst cutoffs satisfy
$$n_{\min}(F)=n_{\rm ord}(F)=F+1\qquad(2\le F\le5)$$
when all gaps are at most $F$.
\end{proposition}
\end{samepage}

\begin{proof} The lower bounds are in Proposition~\ref{ss:lower}. We start with the geometry in the first $2$ cases for ordinary spheres. The gap sets contained in $\{1,2,3\}$ are
$$\emptyset,\quad\{1\},\quad\{1,2\},\quad\{1,3\},\quad\{1,2,3\}$$
and we must separate them by sizes up to $F+1$, those with largest gap at most $2$ in size $3$. Size $2$ recognizes $\emptyset$ by Lemma~\ref{ss:phase}. All other lists lie on single phase circles, since the squares $(p_i\bar p_j)^2$ in the proof of that lemma are constant in any unitary coordinates. Take a character $p$ and generate an equivalence relation by co-occurrence in $\mathcal L_2,\ldots,\mathcal L_{F+1}$.

Let first $G=\{1,\ldots,F\}$. The proof of Proposition~\ref{ss:lower} uses only the commutations at distances $1,\ldots,n-1$ in size $n$, so it applies for $n\le F+1$. All lists are regular polygons with at most $F+1$ vertices, and the class of $p$ is finite. For the other nonempty gap sets the class is infinite, by the rank-one construction of Lemma~\ref{ss:phase} with positive weights proportional to those displayed.
$$
\begin{array}{|c|l|l|}\hline
G&\text{phases}&\text{weights}\\ \hline
\{1\}&\text{vertices of any acute triangle}&\text{barycentric coordinates of }0\\
\{1,2\}&1,e^{i\theta},e^{-i\theta},-1,\ \frac\pi3<\theta<\frac{2\pi}3&-\cos\theta-\cos2\theta,1,1,\cos\theta-\cos2\theta\\
\{1,3\}&\lambda,-\lambda,\mu,-\mu&1,1,1,1\\ \hline
\end{array}
$$
This settles $F=2$. For $F=3$ it remains to separate the $3$ sets in the table. In each case the ratios of phases contain an open arc, so the component of the class of $p$ is $\mathbb Tp$, as in Theorem~\ref{ss:finite}. By the proof of Theorem~\ref{ss:unmarked} we may assume that the identification of the $2$ circles is $\lambda\to\omega\lambda$ or $\lambda\to\omega\bar\lambda$. Thus it is enough to find, up to rotation and reflection, a list which belongs to one relation and not to the other.

Consider an irreducible point near a list with distinct phases, and let $D_j$ be generated by $D$ and its first $j-1$ translates, with $D$ as in the proof of Proposition~\ref{ss:lower}. In size $3$ with $1\in G$ the algebra $D_2$ is abelian. If $D_2=D$, the list is a regular triangle as before. Otherwise $D$ has dimension $2$ and $D_2$ has dimension $3$. Then $D$ is spanned by $1$ and a projection $P$ of rank one orthogonal to $UPU^*$. In terms of the weights $w_j$ of a unit vector of the range of $P$ in the eigenbasis of $U$ this means $\sum_jw_j\lambda_j=0$. If $3\in G$ we have in addition
$$\Big|\sum_jw_j\lambda_j^3\Big|\in\{0,1\}$$
since $P$ commutes with $U^3PU^{-3}$. These conditions persist in the limit. For the acute triangle $1,e^{i\theta},e^{-i\theta}$ with $\theta=5\pi/9$ the first condition gives weights proportional to $-2\cos\theta,1,1$. The second sum is then proportional to $\cos3\theta-\cos\theta\ne0$. It has absolute value less than one, as the cubes are not equal. This triangle is therefore in $\mathcal L_3$ for $\{1\}$, but neither for $\{1,3\}$ nor for $\{1,2\}$, where only regular triangles occur.

Finally compare $\{1,2\}$ and $\{1,3\}$ in size $4$. Any rectangle $\lambda,-\lambda,\mu,-\mu$ is in $\mathcal L_4$ for $\{1,3\}$. For $\{1,2\}$ the algebra $D_3$ is abelian. If $2$ consecutive algebras among $D_1,D_2,D_3$ agree, the list is a square. Otherwise their dimensions are $2,3,4$. For a generating projection $P$ of $D$, exactly $3$ of the $4$ joint cells of $P,UPU^*$ occur. The equal ranks of $P,UPU^*$ give equal dimensions for the off-diagonal cells. Replacing $P$ by $1-P$ if needed gives $P\perp UPU^*$ with $P+UPU^*\ne1$, hence $P$ has rank one. The projection $U^2PU^{-2}$ commutes with $P$ and is not equal to it, so it is orthogonal to $P$. In the limit the weights satisfy
$$\sum_jw_j\lambda_j=0,\qquad \sum_jw_j\lambda_j^2=0$$
and on a rectangle the second sum is a convex combination of $\lambda^2$ and $\mu^2$. Hence $\mu^2=-\lambda^2$ and the rectangle is a square. This separates the last $2$ sets.

We now give a uniform argument up to $F=5$, allowing signs. Put $n=F+1$ and form the classes generated by co-occurrence through size $n$. Size $2$ detects the empty gap set as before. We show that for $G\ne\emptyset$ these classes are finite precisely for $G=\{1,\ldots,F\}$.

First suppose every distance from $1$ to $F$ is a gap. In any limiting list through size $n$, choose a label $a$ nonzero at one point. By Lemma~\ref{ss:phase} it is nonzero throughout the list. At nearby irreducible points write $z_a=|z_a^*|U$ by polar decomposition. For each $i$ the first $k$ translates of $b_i=z_iU^*$ by $U$ generate an abelian algebra $D_k$ for $k$ at most the matrix size. Indeed the argument of Lemma~\ref{ss:polar} uses only $a,i$ for this assertion, so all signs are positive. As in Proposition~\ref{ss:lower} the chain stabilizes, immediately for scalar $b_i$ and otherwise by the dimension bound. Conjugation by $U$ permutes at most $n$ minimal projections of the stabilized algebra. Thus, with $l=\operatorname{lcm}(1,\ldots,n)$,
$$[U^l,b_i]=0\quad(i\in I),\qquad U^l\in\mathbb C1$$
by irreducibility. At the limit all phases of coordinate $a$ therefore differ by $l$th roots of unity. This holds along chains with the same $a$, and the finitely many sign changes in Lemma~\ref{ss:phase} give finiteness.

Otherwise choose $d\in S$ with $1\le d\le F$. On $e_0,\ldots,e_{n-1}$ take the shift $Ue_j=e_{j+1}$ except at $d-1,n-1$, where we put
$$Ue_{d-1}=c e_0+s e_d,\qquad Ue_{n-1}=-s e_0+c e_d,\qquad c^2+s^2=1,\quad c,s>0$$
The vector $e_0$ is cyclic. A return to $0$ in fewer than $n$ steps must repeat the cycle of length $d$, so its spectral measure has all gap moments zero. This gives a list on each phase circle by Lemma~\ref{ss:phase}, since cyclicity gives simple spectrum with positive weights. At $c=0$ the spectrum is a rotated regular $n$-gon, while at $c=1$ it consists of $\mu_d$ and $\mu_{n-d}$ with a repeated root at $1$. Thus ratios of phases contain an arc, by following the eigenvalues continuously. As in Theorem~\ref{ss:finite} this recovers each phase circle. On a circle through a point of just one facet we may normalize the identification by Lemma~\ref{ss:circle}.

We can now test $F\in S$. In the preceding construction take $d=F$ and $c$ near $1$. All phases are near $\mu_F$ but their $F$th powers cannot coincide, since they are $F+1$ distinct points. This is impossible for a gap by the proof of Theorem~\ref{ss:polygon}. Likewise we can test any $d\le n/2$, using $2$ disjoint nearby rotations of $\mu_d$ with equal weights when $d\in S$.

If $F\in S$, reduce the gap bound by one and use induction, starting with the empty set and $\{1\}$. When $F$ is a gap, apart from the full gap set the possibilities are
$$
\begin{array}{c|l}
F&G\\ \hline
2&\text{none}\\
3&\{1,3\}\\
4&\{1,2,4\}\\
5&\{1,3,5\},\quad\{1,2,4,5\},\quad\{1,2,3,5\}
\end{array}
$$
by the Arf rule on $[0,F]$. At $F=5$ the tests at $2,3$ separate the $3$ possibilities. This completes the proof.
\end{proof}

\medskip
\noindent\textit{Open questions.} Is $n_{\min}(F)=F+1$ for every $F\ge6$? Can one recognize the regular polygons without the classification of circle groups? The sharp $2$-letter test in Theorem~\ref{ss:norm} uses the marking.

The finite polygon moment ranks are checked by \texttt{check.py}.

\section{Quaternionic sections and their spectra}

In the binary description of the octonions by Albuquerque and Majid \cite{AM}, the associator sign on the $7$ nonzero binary triples has exponent given by the determinant. Positive maximal sets are punctured planes, the lines of the Fano plane. In the usual octonion basis $e_a$ indexed by all $8$ triples with $e_0=1$, a line together with $0$ spans a quaternion algebra. Its $4$ remaining coordinates span the orthogonal complement. For the admissibility test in the proof of Theorem~\ref{ss:rfd} we have
$$q(a,b,c,d)=(-1)^{\det(b+a,c+a,d+a)}$$
by expansion. Thus admissible sets have affine span of dimension at most $2$, and the maximal ones are affine planes with $0$ removed if present. Those through $0$ give the ordinary sections on the lines. Their complementary cosets give twisted sections with negative sign on distinct triples, since the sum of $2$ coset elements lies outside the coset. The characters alone see the lines. Their complements are then specified by the recovered incidence.

The recovered incidence specifies the planes. Choose an octonion realization with that indexing, without assuming that the sign determines the oriented multiplication. Following Baez \cite{baez}, for any quaternion subalgebra $Q$ choose a unit $\ell\perp Q$ and write $y=a+b\ell$. In these coordinates
$$(a+b\ell)(c+d\ell)=(ac-\bar d b)+(da+b\bar c)\ell$$
For $U$ a real $4$-plane let $A_Uf(y)$ be the average of $f(yu)$ over the uniform probability on $S(U)$. Each right translation is orthogonal on $\mathbb R^8$. Integration therefore defines an $L^2$ contraction, preserving each harmonic degree. For $U=Q$ we have
$$A_Q f(a,b)=\int_{S^3}f(aq,bq^{-1})\,dq$$
This operator is self-adjoint since replacing $q$ by its inverse preserves measure and gives the inverse right translation.

\begin{samepage}
\begin{proposition}\label{ss:comp}
For a real $4$-plane $U$ the averages satisfy
$$A_U f=0\quad(f\text{ odd}),\qquad A_{U^\perp}H=(-1)^t A_U H$$
for every homogeneous harmonic polynomial $H$ of degree $2t$.
\end{proposition}
\end{samepage}

\begin{proof} The first assertion is antipodal symmetry. For the second we use the homogeneous form of the Pizzetti formula. For related integral formulas see De Bie, Sommen and Wutzig \cite{pizz}. For a homogeneous harmonic polynomial $H$ of degree $2t$ we have
$$\int_{S(U)}H(u)\,du=\kappa_t(\Delta_U^t H)(0),\qquad \Delta_{U^\perp}^t H=(-1)^t\Delta_U^t H$$
with the same positive constant for every $4$-plane. Indeed integrate against a standard Gaussian in $U$. The expectation of the polynomial is $\Delta_U^t H(0)/(2^t t!)$ by the independent one-dimensional moments. Divide by the radial moment of order $2t$. The second identity follows by commutation from $(\Delta_U+\Delta_{U^\perp})H=0$. Apply this to $u\to H(yu)$, harmonic for every unit $y$.
\end{proof}

The last assertion is a case of a rule for all dimensions. Write $(x)_t=x(x+1)\ldots(x+t-1)$.

\begin{samepage}
\begin{proposition}\label{ss:allcomp}
Let $U\subset\mathbb R^d$ be a subspace of dimension $k$, with $1\le k\le d-1$. For every homogeneous harmonic polynomial $H$ of degree $2t$ on $\mathbb R^d$ we have
$$\int_{S(U^\perp)}H=(-1)^t\,\frac{(k/2)_t}{((d-k)/2)_t}\int_{S(U)}H$$
for the uniform probability measures. Thus a section and its complement carry the same information.
\end{proposition}
\end{samepage}

\begin{proof} For a standard Gaussian vector in $U$ the radial moment of order $2t$ is $2^t(k/2)_t$. The computation in the previous proof gives
$$\int_{S(U)}H=\frac{(\Delta_U^tH)(0)}{4^t\,t!\,(k/2)_t}$$
and the same formula holds for $U^\perp$ with $d-k$ in place of $k$. Since $\Delta_{U^\perp}^tH=(-1)^t\Delta_U^tH$, we obtain the result.
\end{proof}

For $k=1$ the left side is the average over an equator, and on the right we have the value of $H$ at its pole.

Denote by $\mathcal H_n(\mathbb R^m)$ the complex homogeneous harmonic polynomials of degree $n$, also viewed on the sphere. We use the classical harmonic decomposition as presented by Dai and Xu \cite{dai}, with scalar product $\langle f,g\rangle=\int f\bar g$ for uniform probability on the sphere. Put $r=|a|^2$, $s=|b|^2$. The law of $r$ on $S^7$ is proportional to $r(1-r)\,dr$ by polar coordinates in each $4$-space, and the $2$ directions are independent uniform conditional on $r$. Let $P_k^{l,m}$ be the monic degree-$k$ orthogonal polynomial for $r^{l+1}(1-r)^{m+1}\,dr$ on $[0,1]$.

\begin{samepage}
\begin{lemma}\label{ss:branch} The summands of $\mathcal H_n(\mathbb R^8)$ for this splitting are the orthogonal spaces spanned by
$$P_k^{l,m}(r) H_l(a) H_m(b),\qquad H_l,H_m\text{ harmonic},\qquad l+m+2k=n$$
with $k,l,m\ge0$. Under the separate right unit quaternion actions the summand with indices $l,m,k$ is
$$(V_l\otimes V_m)^{\oplus(l+1)(m+1)},\qquad V_l=\operatorname{Sym}^l(\mathbb C^2)$$
as a representation of $SU(2)\times SU(2)$.
\end{lemma}
\end{samepage}

\begin{proof} Decompose polynomials separately in $a,b$ into harmonic polynomials times radial powers. On the unit sphere $s=1-r$, so at angular degrees $l,m$ the available radial polynomials have degree at most $k=(n-l-m)/2$ for matching parity. Orthogonality to degrees at most $n-2$ with that parity reduces to
$$\int_0^1 P(r)r^j r^{l+1}(1-r)^{m+1}\,dr=0\qquad(0\le j<k)$$
by the polar density and homogeneity. This leaves precisely the multiples of $P_k^{l,m}$. This is the degree-$n$ harmonic subspace.

Identify $S^3$ with $SU(2)$. The matrix coefficients of $V_l$ form the degree-$l$ harmonics. Indeed the highest coefficient is a power of an isotropic linear form in $4$ real coordinates, and left and right multiplication preserve harmonicity and span the other coefficients by irreducibility. Irreducibility follows on binary forms from the distinct diagonal weights and the $2$ infinitesimal off-diagonal operators joining successive monomials. Schur orthogonality gives $(l+1)^2$ independent coefficients, the full dimension by harmonic decomposition. Right multiplication acts on the column indices, proving the multiplicity assertion.
\end{proof}

The nonlinear use of $q$ and $q^{-1}$ in $2$ right actions is important. Haar averaging here need not be a projection.

\begin{samepage}
\begin{theorem}\label{ss:spec}
On the column indices in Lemma~\ref{ss:branch}, the action of $A_Q$ is
$$
\int_{S^3}V_l(q)\otimes V_m(q^{-1})\,dq=
\begin{cases}
0&l\ne m\\
\frac{1}{l+1}\Sigma&l=m
\end{cases}
$$
where $\Sigma(v\otimes w)=w\otimes v$. In degree $2t$ the multiplicities are
$$\operatorname{mult}(1/a)=\frac{a^3(a+1)}2,\qquad \operatorname{mult}(-1/a)=\frac{a^3(a-1)}2$$
for $1\le a=l+1\le t+1$. All remaining eigenvalues are zero.
\end{theorem}
\end{samepage}

\begin{proof} In orthonormal bases Schur orthogonality reads
$$\int (V_l(q))_{ij}(V_m(q^{-1}))_{uv}\,dq =\frac{\delta_{lm}\delta_{iv}\delta_{ju}}{l+1}$$
where on the right distinct representations give zero. This is the flip on the matched spaces. The symmetric and alternating squares have dimensions $a(a+1)/2$ and $a(a-1)/2$. Multiply each by the $a^2$ choices of row indices. For each $l\le t$ the radial index is $k=t-l$.
\end{proof}

For instance on quadratic harmonics the dimensions of the nonzero eigenspaces are $1,12,4$ with eigenvalues $1,1/2,-1/2$. On quartics the rank is $1+16+81=98$. A single quaternionic section therefore loses most harmonics even at fairly small degrees. In degree $2t$ the growth rates are
$$\sum_{a=1}^{t+1}a^4\sim\frac{t^5}5,\qquad \binom{2t+7}{7}-\binom{2t+5}{7}\sim\frac{8t^6}{45}$$
for the rank and the full harmonic dimension, respectively. Consequently no fixed finite collection of such operators can be injective in every even degree.

The flip gives an inversion of a single section on the part that it sees, by a differential operator. Take orthonormal coordinates $x_0,\ldots,x_3$ on $Q$ and put
$$L_Q=\sum_{0\le i<j\le3}(x_i\partial_j-x_j\partial_i)^2$$
which is tangent to $S^7$ and differentiates only along rotations of $Q$.

\begin{samepage}
\begin{theorem}\label{ss:local}
Let $P_Q$ be the orthogonal projection onto the closure of the range of $A_Q$ in $L^2(S^7)$. Then
$$(1-L_Q)A_Q^2=P_Q,\qquad \|(1-L_Q)^{1/2}A_Qf\|_2=\|P_Qf\|_2$$
so the visible part of $f$ is recovered from $A_Qf$ by averaging once more and applying an operator of order $2$.
\end{theorem}
\end{samepage}

\begin{proof} On a summand of Lemma~\ref{ss:branch} the operator $L_Q$ acts on $H_l(a)$ alone, as the Laplacian of $S^3$, with eigenvalue $-l(l+2)$. Thus $1-L_Q$ is the scalar $(l+1)^2$. By Theorem~\ref{ss:spec} the operator $A_Q^2$ is $(l+1)^{-2}$ on the summands with equal angular degrees, whose closed span is the closure of the range, and zero on the others. Parseval on these summands gives both domain inclusions and both identities for every $f\in L^2(S^7)$.
\end{proof}

\section{Quadratics and the Fano kernels}

How much do several sections see together? In degree $2$ we can realize all the averages on a single exterior power. The formula applies to every subspace $U$ containing the unit, whether or not it is a subalgebra. Write $T_\Lambda$ for the action of a symmetric matrix $T$ on $\Lambda^3\mathbb R^7$ as a derivation.

\begin{samepage}
\begin{theorem}\label{ss:wedge}
There is an isomorphism $\mathcal H_2\simeq\Lambda^3\mathbb R^7\otimes_{\mathbb R}\mathbb C$, where $\mathbb R^7$ is the space of imaginary octonions, such that for every subspace $U=\mathbb R\oplus U_0$ of dimension $k$ we have
$$A_U=\frac{2(P_{U_0})_\Lambda+2-k}{k}$$
with $P_{U_0}$ the orthogonal projection onto $U_0$. In particular for quaternion subalgebras $A_Q=\frac12\big((P_{Q_0})_\Lambda-1\big)$, with eigenvalues $1,\frac12,0,-\frac12$ of multiplicities $1,12,18,4$.
\end{theorem}
\end{samepage}

\begin{proof} Write $R_q$ for right multiplication by $q$. For orthogonal imaginary units $u,v$ we have $R_u^2=-1$, $R_u^{\mathsf t}=-R_u$ and $R_uR_v=-R_vR_u$. Fix an orthonormal basis $v_1,\ldots,v_7$ of the imaginary space, with $R_i=R_{v_i}$. The $35$ matrices
$$R_iR_jR_k\qquad(i<j<k)$$
are symmetric. The product of $2$ different ones is, up to sign, a product of $2$, $4$ or $6$ distinct factors $R_i$. Such a product anticommutes with each of its factors, so its trace is zero. Each $R_iR_jR_k$ anticommutes with the other $4$ generators, and has trace zero too. By dimension we have a basis of the traceless symmetric matrices, hence of $\mathcal H_2$ via $S\to y^{\mathsf t}Sy$. Antisymmetrization in the $3$ factors gives the isomorphism with $\Lambda^3\mathbb R^7$, independently of the basis.

Choose the basis such that $v_1,\ldots,v_{k-1}$ span $U_0$. The average of $q_iq_j$ over the unit sphere of $U$ is $\delta_{ij}/k$, so $A_U$ acts on symmetric matrices by
$$S\to\frac1k\Big(S-\sum_{i=1}^{k-1}R_iSR_i\Big)$$
and $-R_iSR_i$ is $S$ if $R_i$ commutes with $S$, and $-S$ if it anticommutes. For $S=R_aR_bR_c$ the first case occurs exactly when $i\in\{a,b,c\}$. If $x$ of the $3$ indices are smaller than $k$, we obtain the eigenvalue
$$\frac{1+x-(k-1-x)}k=\frac{2x+2-k}k$$
and $x$ is the eigenvalue of $(P_{U_0})_\Lambda$ on $v_a\wedge v_b\wedge v_c$. At $k=4$ the multiplicities are $\binom3x\binom4{3-x}$.
\end{proof}

Thus a weighted average of operators $A_U$ on $\mathcal H_2$, with fixed $k$, depends only on the average of the projections. The first case is $k=2$. For an imaginary unit $u$ let $A_u$ be the average over the unit circle of the complex subalgebra $\mathbb R+\mathbb Ru$. Since $(yp)q=y(pq)$ for $p,q$ in this subalgebra, by alternativity, $A_u$ is the orthogonal projection onto the functions on $S^7$ invariant under a free circle action, with quotient $\mathbb C\mathbb P^3$. For harmonic analysis on this quotient, and on its quaternionic analogue, see Grinberg~\cite{grin}.

\begin{samepage}
\begin{corollary}\label{ss:complex}
Let $u_1,\ldots,u_m$ be imaginary units, with positive weights $w_j$ of sum one, and put $r=\dim\operatorname{span}(u_1,\ldots,u_m)$. Then
$$\dim\bigcap_{j=1}^m\ker(A_{u_j}|_{\mathcal H_2})=\binom{7-r}3$$
and $\sum_jw_jA_{u_j}$ is scalar on $\mathcal H_2$ if and only if $\sum_jw_ju_ju_j^{\mathsf t}=\frac17I$ on $\mathbb R^7$. So $5$ complex sections are needed for injectivity on $\mathcal H_2$, and $7$ for exactness, with equality precisely for orthonormal bases with equal weights.
\end{corollary}
\end{samepage}

\begin{proof} By the theorem $\sum_jw_jA_{u_j}=T_\Lambda$ with $T=\sum_jw_ju_ju_j^{\mathsf t}$. Diagonalize $T$ with eigenvalues $t_1,\ldots,t_7\ge0$. Then $T_\Lambda$ has the eigenvalues $t_a+t_b+t_c$. Exactly $r$ of the $t_a$ are different from zero, which gives the dimension of the kernel, as the $A_{u_j}$ are projections. All the sums are equal precisely when all $t_a$ are equal, to $1/7$ by taking the trace. Then $m\ge7$, and for $m=7$ the vectors $\sqrt{7w_j}\,u_j$ are the columns of an orthogonal matrix, so they have norm one and $w_j=1/7$.
\end{proof}

We now take the $7$ quaternionic sections of the Fano plane. Use real coordinates $x_i$ with $i\in\mathbb F_2^3$ and set $u_i=x_i^2$. For each nonzero binary functional $c$, the $2$ halves of the split are $c(i)=0,1$. The first is the quaternionic section. Write $s_c=\sum_i(-1)^{c(i)}u_i$, including $s_0$.

\begin{samepage}
\begin{theorem}\label{ss:fano}
Let $\mathcal A_F f=(A_{Q_j}f)_{j=1}^7$ for the $7$ Fano lines. In harmonic degrees $2,4$ the joint ranks and nullities are
$$
\begin{array}{|c|cc|}\hline
n & \operatorname{rank}(\mathcal A_F|_{\mathcal H_n}) & \dim\ker(\mathcal A_F|_{\mathcal H_n})\\ \hline
2&35&0\\
4&259&35\\ \hline
\end{array}
$$
and all homogeneous quadratics, including the radial term, are recovered.
\end{theorem}
\end{samepage}

\begin{proof} The common kernel is the orthogonal complement of the sum of the ranges, by self-adjointness. Work first in all homogeneous polynomials of a fixed degree, restricted to $S^7$. Restriction is injective by scaling. By Lemma~\ref{ss:branch} and Theorem~\ref{ss:spec} the range for each split consists precisely of equal angular degrees on both sides, with arbitrary allowed radial factors. In degree $2$ it contains the $2$ radial sums and all $x_i x_j$ crossing the split. Every pair can be split, and the radial sums span all $s_c$, a basis of the squares.

In degree $4$ the possibilities are the $3$ quadratic products of the $2$ radial sums, crossing $x_i x_j$ times either radial sum, and products of trace-free quadratics from opposite halves. Separate the monomials by the set of variables with odd exponent. This separation preserves each listed span.

For $4$ odd variables all $70$ monomials occur. Indeed $4$ distinct points either form an affine plane, separable $2$ by $2$ by a functional nonconstant on it, or are affinely independent, allowing any prescribed binary partition by an affine functional. Its constant part only interchanges the halves. The products of $2$ off-diagonal quadratics give the monomials.

For $2$ fixed odd variables $i,j$, divide out $x_i x_j$. If the points are in the same half, the available forms are differences $u_k-u_l$ on the opposite half. The $3$ such opposite halves cover the $6$ other points, since a point outside the affine line through $i,j$ can be separated from the line. They meet pairwise, by independence of distinct nonzero binary functionals. Thus the differences span a $5$-dimensional space. Modulo it all $6$ other squares have the same class $v$. When the points are split, the radial sums give precisely $u_i+3v$ and $u_j+3v$ in this quotient, gaining $2$ dimensions. The contribution is $28\cdot7$.

With all exponents even, radial polynomials span the $8$ squares $s_c^2$ and the $7$ products $s_0s_c$ for $c\ne0$. In the split specified by $c$, the trace-free diagonal forms on each side are spanned by $s_a+s_{a+c}$ and $s_b-s_{b+c}$, respectively, with $a,b\notin\{0,c\}$. This follows by restricting the binary characters to the halves. Products and their versions with $a,b$ interchanged give exactly the span of
$$s_a s_b-s_{a+c}s_{b+c}, \qquad a,b\notin\{0,c\}$$
since the other cross difference has the same form on replacing $b$ by $b+c$. For fixed nonzero $a+b$ there are $3$ unordered pairs of distinct nonzero indices with that sum. Every difference between their products occurs, by translating one pair to another. No translation here introduces zero. This adds exactly $7\cdot2$ dimensions. Equal indices contribute only squares. We obtain $8+7+14=29$.

Adding the contributions of $4,2,0$ odd variables in that order gives
$$70+28\cdot7+29=295,\qquad \binom{11}4-295=35$$
for the rank and nullity on all quartics. Degrees $0$ and $2$ are fully seen and invariant, so the entire kernel lies in the $294$-dimensional harmonic quartic space. The rank on this space is therefore $294-35=259$.
\end{proof}

Quartics are not an exception. In every even degree from $4$ on the Fano configuration misses something.

\begin{samepage}
\begin{theorem}\label{ss:fanohigh}
Any $m$ quaternionic sections which are jointly injective on $\mathcal H_{2t}$ satisfy
$$m\ \ge\ \frac{\dim\mathcal H_{2t}}{\sum_{a=1}^{t+1}a^4}=\frac{2t+3}9\left(4-\frac5{3(t+1)(t+2)-1}\right)$$
with the right side increasing in $t$. The $7$ Fano sections are injective on $\mathcal H_{2t}$ only for $t=0,1$.
\end{theorem}
\end{samepage}

\begin{proof} The first inequality follows from the rank in Theorem~\ref{ss:spec}. With $s=t+1$ we have
$$
\begin{aligned}
\sum_{a=1}^sa^4&=\frac{s(s+1)(2s+1)}{30}\,(3s^2+3s-1)\\
\dim\mathcal H_{2t}&=\frac{s(s+1)(2s+1)}{90}\,(2s-1)(2s+1)(2s+3)
\end{aligned}
$$
and the quotient is $(2s-1)(2s+1)(2s+3)/(9s^2+9s-3)$. Since $9(4s^2+4s-3)=4(9s^2+9s-3)-15$, this is the displayed expression, a product of $2$ positive increasing factors. At $t=7$ it equals $323/43>7$. This proves the second assertion for $t\ge7$.

For $2\le t\le6$ we use the splitting by the set $J$ of variables with odd exponent, as in the previous proof. Here the coordinates are labeled by $0,\ldots,7$ in binary. Multiplication by $|x|^2$ embeds the common kernel in homogeneous degree $2t-2$ into that in degree $2t$. The quotient is the kernel on $\mathcal H_{2t}$. In the following table we subtract the $2$ dimensions for one set $J$.
$$
\begin{array}{|c|ccccc|}\hline
2t&4&6&8&10&12\\ \hline
J&\{0,1\}&\{0,1\}&\{0,1,2,3\}&\{0,1,2,3\}&\{0,\ldots,7\}\\
\text{kernel}&1&3-1&4-1&37-4&7-0\\ \hline
\end{array}
$$
The entry in degree $4$ comes from the contributions in the proof of Theorem~\ref{ss:fano}. The others are ranks of integer matrices with at most $120$ columns, and the program \texttt{fano\_degrees.py} gives the kernels exactly.
\end{proof}

For the full dimensions we use exact elimination over $\mathbb Q$. Affine permutations of the binary labels preserve the joint range. Indeed they permute the splits, possibly exchanging their halves, which preserves the equal angular degrees. The even sets $J$ have representatives and orbit sizes
$$\begin{array}{c|rrrrrr}
J&\emptyset&01&0123&0124&012345&01234567\\ \hline
\#\text{orbit}&1&28&14&56&28&1
\end{array}$$
where a string lists the elements. The $4$-sets are affine planes or affine bases. For each representative we split the monomials further by commuting affine involutions preserving $J$. For each character, sum the columns on every orbit with the corresponding signs, omitting orbits where the character is nontrivial on the stabilizer. This computes the rank on that character space by projection. Adding the ranks with the indicated multiplicities and subtracting the preceding homogeneous rank gives the following results from \texttt{fano\_exact.py}.
$$
\begin{array}{|c|rrrrrrr|}\hline
2t&2&4&6&8&10&12&14\\ \hline
\dim\mathcal H_{2t}&35&294&1386&4719&13013&30940&65892\\
\text{seen}&35&259&1281&4194&11655&26635&55007\\
\text{invisible}&0&35&105&525&1358&4305&10885\\ \hline
\end{array}
$$
The seen part is at most $7\sum a^4$, so its proportion is at most $63/(8t)$ up to lower order terms.

The Fano operators in the first $2$ even degrees are tested by \texttt{check.py}.

\section{Inversion by rotations}

Can rotations of one section recover what the $7$ Fano sections miss? Write $G_2=\operatorname{Aut}(\mathbb O)$. It acts transitively on orthonormal pairs of imaginary units, by extending each pair to a basic triple \cite{baez}. This gives transitivity on quaternion subalgebras as well as on pairs of points on $S^6$ with a given scalar product. These $2$ consequences play different roles.

\begin{samepage}
\begin{lemma}\label{ss:irr}
Under $G_2$ we have the multiplicity-free decomposition
$$\mathcal H_n(\mathbb R^8)\simeq\bigoplus_{b=0}^n\mathcal H_b(\mathbb R^7)$$
where the copy of type $b$ is obtained by projecting $x_0^{n-b}Y_b(x')$ to degree $n$ harmonics as $Y_b$ ranges over $\mathcal H_b(\mathbb R^7)$ and $x'=(x_1,\ldots,x_7)$.
\end{lemma}
\end{samepage}

\begin{proof} Decomposing in $x'$ leaves a polynomial in $x_0$ of degree at most $n-b$ and prescribed parity, since $|x'|^2=1-x_0^2$. Removing degrees up to $n-2$ leaves one orthogonal polynomial of degree $n-b$ with positive weight on $(-1,1)$, by polar integration. Its span is generated by the indicated projection. For the irreducibility claim, any intertwiner between $2$ imaginary harmonic degrees gives, by orthogonal extension by zero to $L^2(S^6)$, an integral operator with continuous kernel invariant under $G_2$. Transitivity on pairs with the same scalar product makes the kernel invariant under $SO(7)$. The classical irreducibility and inequivalence for $SO(7)$, as in Dai and Xu \cite{dai}, imply the same commutant statement for $G_2$, proving the assertion.
\end{proof}

\begin{samepage}
\begin{theorem}\label{ss:invert}
The family $(A_{gQ})_{g\in G_2}$ separates even $L^2$ signals. For each $n=2t$ let $f_n$ be the degree-$n$ component of $f$ and $h_n(g)=A_{gQ}f_n$ its measured output. Then
$$N_n=\int_{G_2} A_{gQ}^{\,2}|_{\mathcal H_n}\,dg>0,\qquad f_n=N_n^{-1}\int_{G_2} A_{gQ}h_n(g)\,dg$$
where $dg$ is Haar probability and the inequality means positive definiteness.
\end{theorem}
\end{samepage}

\begin{proof} By self-adjointness we have
$$\langle N_n f_n,f_n\rangle=\int_{G_2}\|A_{gQ}f_n\|_2^2\,dg$$
so the kernel of $N_n$ equals the joint kernel by continuity and full support of Haar probability. Since $g$ respects the octonion product the family transforms by conjugation. Thus this kernel is a sum of types in Lemma~\ref{ss:irr}. It suffices to show that the range of the fixed $A_Q$ has a nonzero projection on every one of those types.

Write the first quaternion coordinates as $x_0,\ldots,x_3$, the others as $x_4,\ldots,x_7$. Put $u=x_1+i x_2$, $v=x_4+i x_5$. For even $b=2l$ take $Y_b=u^l v^l$. For odd $b=2l-1$ take $Y_b=u^{l-1}v^l$. Both are harmonic in the imaginary variables. Set $k=t-l$. In the first case put $H=Y_b$, in the second $H=x_0Y_b$. In both cases $H$ has harmonic degree $l$ in each quaternion variable, and
$$x_0^{n-b}Y_b=x_0^{2k}H$$
The range contains $P_k^{l,l}(r)H$ by Theorem~\ref{ss:spec}. The scalar product $\langle P_k^{l,l}(r)H,x_0^{2k}H\rangle$ is a strictly positive constant times
$$\int_0^1 P_k^{l,l}(r) r^k r^{l+1}(1-r)^{l+1}\,dr$$
Indeed the $2$ angular integrals contain the squared modulus of the nonzero angular factors and the first also contains the even coordinate power. The integral is the squared norm of the monic orthogonal polynomial. The same scalar product is obtained after projecting the second argument to harmonic degree $n$, proving the required overlap. All odd degrees vanish by Proposition~\ref{ss:comp}. Orthogonal summation completes the proof in $L^2$.
\end{proof}

The inversion is degree by degree. In fact $\operatorname{Tr}(N_{2t})$ is $\sum_{a=1}^{t+1}a^2$ by Theorem~\ref{ss:spec}. Its mean eigenvalue tends to zero, ruling out a uniform lower bound.

To find the exact multiplier of the averaged normal operator, we can allow an arbitrary finite measure in place of the uniform measure on a quaternionic section.

For a finite complex Borel measure $\nu$ on $S^7$, set $B_\nu f(y)=\int f(yu)\,d\nu(u)$. Write $d_n=\dim\mathcal H_n$ on $S^7$ and normalize sphere measures to probability.

\begin{samepage}
\begin{theorem}\label{ss:scalar} For an orthonormal basis $Y_1,\ldots,Y_{d_n}$ of $\mathcal H_n$,
$$\left.\int_{G_2} B_{g_*\nu}^* B_{g_*\nu}\,dg\right|_{\mathcal H_n} = \frac1{d_n}\sum_{j=1}^{d_n} \left|\int Y_j\,d\nu\right|^2 I$$
The rotated observations separate $L^2$ signals if and only if the measure has a nonzero moment in each harmonic degree. For the uniform quaternion section the averaged normal operator is
$$N_{2t}=c_t I,\qquad c_t=\frac{15}{(2t+1)(2t+3)(2t+5)}$$
on the harmonic space of degree $2t$.
\end{theorem}
\end{samepage}

\begin{proof} Let $K_n(x,y)=\sum_j Y_j(x)\overline{Y_j(y)}$. On this degree the kernel diagonal of $B_\nu B_\nu^*$ is $\iint K_n(yu,yv)\,d\nu(u)\,d\bar\nu(v)$, independent of $y$ since left multiplication by $y$ is orthogonal and $K_n$ is orthogonally invariant. This is the indicated sum of squares. The same independence holds for $B_\nu^*B_\nu$ since the adjoint integrates right translations by $\bar u$ against $\bar\nu$. Its constant is the same by equality of traces. Rotating the measure leaves it unchanged.

The averaged normal operator commutes with $G_2$ by covariance and is scalar on every type of Lemma~\ref{ss:irr}. The diagonals of the type projections are linearly independent. Indeed for type $b$ the diagonal is a positive constant times
$$(1-x_0^2)^b\,|p_{n-b}(x_0)|^2$$
by transitivity on the imaginary unit sphere and separation of variables in that lemma. Here $p_{n-b}$ is orthogonal for a weight positive on $(-1,1)$ and does not vanish at $1$. Otherwise division by $x_0-1$ would give a lower-degree test with nonzero pairing. Distinct orders of vanishing at $1$ prove independence. Since the identity has constant diagonal $d_n$, the only possible averaged operator is the displayed multiple of the identity. A zero scalar means every rotated observation vanishes on this degree by continuity. Strict positivity gives inversion by the adjoint on each degree. For the quaternion section the scalar is
$$\frac{\operatorname{Tr}(N_{2t})}{d_{2t}}=\frac{\sum_{a=1}^{t+1}a^2}{\binom{2t+7}7-\binom{2t+5}7}=\frac{15}{(2t+1)(2t+3)(2t+5)}$$
as follows by summing the squares and cancelling common factors.
\end{proof}

\begin{samepage}
\begin{corollary}\label{ss:sobolev} Let $\mathcal A f(g,y)=A_{gQ}f(y)$. For every real $s$,
$$\|\mathcal A f\|_{L^2(G_2;H^{s+3/2}(S^7))} \asymp_s \|f\|_{H^s(S^7)}$$
on the even subspace. The shift $3/2$ is unique for a two-sided estimate independent of bandwidth. On the even band through $2T$, the inverse on the range in unweighted $L^2$ has norm $c_T^{-1/2}$.
\end{corollary}
\end{samepage}

\begin{proof} Use squared weights $(1+n(n+6))^s$ in the harmonic expansion. In degree $2t$, Theorem~\ref{ss:scalar} gives the comparison
$$(1+2t(2t+6))^{s+3/2}c_t\asymp_s(1+2t(2t+6))^s$$
since $c_t\asymp(1+t)^{-3}$. Sum first over finite expansions and use completion. Testing individual degrees proves sharpness, and monotonicity gives the finite-band norm.
\end{proof}

The uniform measure on a quaternion subalgebra is just one example. Rotation by automorphisms treats all subspaces of the same dimension in the same way, whether or not they contain the unit or are closed under products.

\begin{samepage}
\begin{theorem}\label{ss:dims}
Let $\mathbb A$ be the quaternions or the octonions, $d=4,8$ its dimension and $\Gamma$ its automorphism group. For a real subspace $U\subset\mathbb A$ of dimension $1\le k\le d$ let $A_Uf(y)$ be the average of $f(yu)$ over $S(U)$. For $f\in\mathcal H_{2t}(\mathbb R^d)$ we have
$$\int_\Gamma\|A_{gU}f\|_2^2\,dg=c_t(d,k)\,\|f\|_2^2,\qquad c_t(d,k)=\frac{(1/2)_t\,((d-k)/2)_t}{((d-1)/2)_t\,(k/2)_t}$$
and zero in odd degrees. For $k<d$ the rotated averages determine the even part of $f$, with sharp Sobolev shift $(k-1)/2$.
\end{theorem}
\end{samepage}

\begin{proof} For $d=8$ we use Theorem~\ref{ss:scalar} with $\nu$ uniform on $S(U)$. Its proof works for $d=4$ as well. Indeed $\Gamma\simeq SO(3)$ is the full rotation group of the imaginary part, so the types $\mathcal H_b(\mathbb R^3)$ are irreducible and inequivalent, and the left multiplications are again orthogonal. Write $G_{2t}$ for the zonal harmonic polynomial of degree $2t$ on $S^{d-1}$ with $G_{2t}(1)=1$. By the addition formula the scalar is
$$c_t(d,k)=\iint_{S(U)\times S(U)}G_{2t}(u\cdot v)\,du\,dv$$
where $u\cdot v$ has even moments $(1/2)_j/(k/2)_j$ of order $2j$. The polynomial is
$$G_{2t}(x)=G_{2t}(0)\sum_{j=0}^t\frac{(-t)_j(t+d/2-1)_j}{(1/2)_j\,j!}x^{2j}$$
by the differential equation of the zonal harmonics. The Vandermonde formula states
$$\sum_{j=0}^t\frac{(-t)_j(t+d/2-1)_j}{(c)_j\,j!}=\frac{(c-t-d/2+1)_t}{(c)_t}=(-1)^t\frac{(d/2-c)_t}{(c)_t}$$
for $c>0$. Taking $c=1/2$ and $x=1$ gives $G_{2t}(0)=(-1)^t(1/2)_t/((d-1)/2)_t$. Integrating term by term replaces $(1/2)_j$ by $(k/2)_j$, so the sum is the same one with $c=k/2$. This proves the formula.

The scalar is strictly positive for $k<d$, and the ratio of its gamma factors is of order $(1+t)^{1-k}$. The Sobolev statement follows as in Corollary~\ref{ss:sobolev}.
\end{proof}

At $d=8,k=4$ the factors $(2)_t$ cancel and we recover $c_t$. For the octonions the first multipliers are as follows.
$$
\begin{array}{|c|ccccccc|}\hline
k&1&2&3&4&5&6&7\\ \hline
c_1(8,k)&1&3/7&5/21&1/7&3/35&1/21&1/49\\
c_2(8,k)&1&2/7&1/9&1/21&1/49&1/126&1/441\\
\text{shift}&0&1/2&1&3/2&2&5/2&3\\ \hline
\end{array}
$$
At $k=8$ everything except the mean is lost. Taking traces, each single operator has Hilbert-Schmidt norm
$$\|A_U|_{\mathcal H_{2t}}\|_{HS}^2=c_t(8,k)\dim\mathcal H_{2t}$$
on the harmonics of degree $2t$. For a complex subalgebra this is the rank of a projection, and we recover $\frac{2t+3}3\binom{t+2}2^2$, the dimension of the harmonics on $\mathbb C\mathbb P^3$. For the dependence on $k$ in the full family of spheres of dimension $k-1$ see Strichartz~\cite{stri}.

\begin{samepage}
\begin{corollary}\label{ss:allrec}
Let $U$ be a subspace of the octonions of dimension $1\le k\le7$. The averages $A_{gU}$ with $g\in G_2$, applied to $f,x_0f,\ldots,x_7f$, determine every $f\in L^2(S^7)$, by
$$f=\sum_{t\ge0}\frac1{c_t(8,k)}\int_{G_2}A_{gU}^*A_{gU}f_{2t}\,dg+\sum_{i=0}^7x_iE(x_if)$$
with $f_{2t}$ the component of degree $2t$, and with $E(x_if)$ computed by the first sum for $x_if$.
\end{corollary}
\end{samepage}

\begin{proof} The first sum is $Ef$ by the theorem, since the averaged normal operator is scalar in each degree. Also $E(x_if)=x_i(f-Ef)$, and the squares of the coordinates have sum one.
\end{proof}

So even the $2$-point averages over $\{u,-u\}$, and the averages over equators, fit into the same pattern.

\section{Finite families of sections}

We ask when finitely many sections determine a signal of bounded degree, and when they reproduce the mean square over all rotations. For circles in the quaternions, Theorem~\ref{ss:dims} gives $c_t(4,2)=1/(2t+1)$ and we can answer both questions.

\begin{samepage}
\begin{theorem}\label{ss:circles}
Let $u_1,\ldots,u_m\in S^2$ be imaginary unit quaternions, and let $A_j$ average over the circles $y\to yq$ in $S^3$, with $q$ in the unit circle of $\mathbb R+\mathbb Ru_j$. The operators $A_1,\ldots,A_m$ are jointly injective on $\mathcal H_{2t}(\mathbb R^4)$ if and only if no nonzero element of $\mathcal H_t(\mathbb R^3)$ vanishes at $u_1,\ldots,u_m$. The least number for injectivity on the even band through degree $2T$ is $2T+1$. For positive weights of sum one we have
$$\sum_{j=1}^mw_j\|A_jf\|_2^2=\int_{SO(3)}\|A_{gu_1}f\|_2^2\,dg$$
for all even $f$ of degree at most $2T$ if and only if the points $\pm u_j$ with weights $w_j/2$ integrate exactly all polynomials of degree at most $2T+1$ on $S^2$.
\end{theorem}
\end{samepage}

\begin{proof} As in Lemma~\ref{ss:branch} we have $\mathcal H_{2t}(\mathbb R^4)\simeq V_{2t}\otimes V_{2t}$, with right multiplications acting on the second factor, which is $\mathcal H_t(\mathbb R^3)$ as a representation of $SO(3)$. The average over a circle group is the projection onto its invariant vectors. On $\mathcal H_t(\mathbb R^3)$ these are the multiples of the zonal harmonic at $u_j$, and the functions orthogonal to it are those vanishing at $u_j$. This proves the first assertion. It shows that $2T+1=\dim\mathcal H_T(\mathbb R^3)$ sections are needed. For each $t\le T$ the evaluations at generic $2T+1$ points span the dual of $\mathcal H_t(\mathbb R^3)$, so this number suffices.

The weighted sum of the projections is $1/(2t+1)$ on $\mathcal H_t(\mathbb R^3)$ precisely when
$$\sum_jw_jf(u_j)\overline{h(u_j)}=\int_{S^2}f\bar h\qquad(f,h\in\mathcal H_t(\mathbb R^3))$$
by the normalization of the zonal harmonics. The products $f\bar h$ with $t\le T$ span all even polynomials through degree $2T$ on $S^2$. Indeed take $f=\bar h=(x_1+\mathrm i x_2)^t$. Then $f\bar h$ is harmonic of degree $2t$, so its rotations span this irreducible space. Odd polynomials have zero sums over $\pm u_j$.
\end{proof}

These are the antipodal designs of Delsarte, Goethals and Seidel~\cite{dgs}, with weights. For instance the $3$ coordinate axes are exact through degree $2$, and the $6$ axes of the icosahedron through degree $4$. For the octonions and their quaternion subalgebras the analogous space $G_2/SO(4)$ has rank $2$, and no such reduction to points on a sphere is available.

For a fixed bandwidth we can replace the integral over rotations by a finite sample. The same multiplier controls the size of the sample. In the Grassmannian designs of Bachoc, Coulangeon and Nebe \cite{bach}, one averages over subspaces of a fixed dimension. Here each subspace must also be a quaternionic subalgebra. We test the squared norms of its averaging operator. This differs from the projection norms used for tight fusion frames by Bachoc and Ehler \cite{ehler}.

Write $M(f)=\int_{G_2}\|A_{gQ}f\|_2^2\,dg$ and $D_T=\sum_{t=0}^T d_{2t}$. A design with positive weights of sum one is $\delta$-tight through $2T$ if
$$(1-\delta)M(f)\le\sum_{j=1}^m w_j\|A_{Q_j}f\|_2^2\le(1+\delta)M(f)$$
for every even signal $f$ in that band.

\begin{samepage}
\begin{theorem}\label{ss:sample} For $0<\delta,\eta<1$, an equal-weight sample of $m$ independent Haar rotations is $\delta$-tight with probability at least $1-\eta$ provided
$$m\ge \frac{3}{\delta^2 c_T}\log\frac{2D_T}{\eta}$$
where $D_T$ is the band dimension. For every $\delta$-tight design, even with unequal weights, we have
$$m\ge\frac{1}{(1+\delta)c_T},\qquad \|\mathcal A^{-1}_{\rm design}\|\le\frac{1}{\sqrt{(1-\delta)c_T}}$$
with the inverse taken on the range of the observation map for the weighted data norm.
\end{theorem}
\end{samepage}

\begin{proof} On the band take the block sum of $c_t^{-1}A_{gQ}^2$. The random matrix is positive with mean identity and norm $c_T^{-1}$ by Theorems~\ref{ss:spec} and \ref{ss:scalar}. For independent copies $X_1,\ldots,X_m$ the matrix Chernoff bound of Tropp \cite{tropp} gives
$$P\left(\left\|\frac1m\sum_{j=1}^m X_j-I\right\|>\delta\right)\le 2D_T\exp\left(-\frac{m c_T\delta^2}3\right)\le\eta$$
under the stated sample bound. The scalar simplifications follow by integrating $\log(1+x)\ge x-x^2/2$ and $-\log(1-x)\ge x$ from zero to $\delta$. Undoing the block scaling yields the inequalities and the inverse bound. Conversely each section has a unit eigenvector of eigenvalue one in degree $2T$. Test this vector to see that its design weight is at most $(1+\delta)c_T$, and sum.
\end{proof}

\begin{samepage}
\begin{theorem}\label{ss:optimal}
On the even band through degree $2$ the minimum numbers of quaternionic sections for injectivity and exact tightness are
$$m_{\rm inj}=3,\qquad m_{\rm tight}=7$$
respectively. The tight designs attaining equality are precisely the equally weighted Fano configurations up to octonion automorphisms and reordering.
\end{theorem}
\end{samepage}

\begin{proof}
$2$ sections have total rank at most $34$ on a space of dimension $35$. For sufficiency we give an integer certificate. Write $e_A=\sum_{i\in A}e_i$ in the basis indexed by binary numbers from $0$ to $7$ with unit $e_0$. Take the planes spanned by $e_0,e_A,e_B,e_Ae_B$ for the following pairs
$$(\{1\},\{2\}),\qquad (\{4,7\},\{1,2,5\}),\qquad (\{2,7\},\{1,3,5\})$$
The last vectors are $-e_3$, $-e_1+e_2+2e_6$ and $-e_1+e_2+e_3-e_4+e_6-e_7$. To check this, use $e_xe_y=(-1)^\theta e_{x\oplus y}$ with $x=(a,b,c)$ and $y=(u,v,w)$ in increasing bit order and $\theta=au+bv+cw+av+aw+bw+abw+acv+bcu$. This is the table used in \texttt{octonions.py}. Indeed the $7$ imaginary right multiplication matrices square to $-I$ and pairwise anticommute by substitution, so the unital product composes the norm.

For the $4$ mutually orthogonal columns $h$ of any plane set $L=\prod_h\|h\|^2$ and $P=\sum_h(L/\|h\|^2)hh^{\mathsf t}$. In the $36$ upper triangular positions take as rows $I$, then for each plane $P$ and all $hv^{\mathsf t}+vh^{\mathsf t}$ for columns $v$ of $LI-P$. These quadratics are in the joint span of ranges by Theorem~\ref{ss:spec}. The integer matrix has rank $36$ modulo $1009$. For reproducibility, read rows in order and subtract the normalized row at each earlier pivot in increasing column order, multiplied by the current entry there. At a new first nonzero position divide by that entry and store the row there. The successive ranks including $I$ are $18,33,36$ as verified by \texttt{check.py}. This proves full rank over the reals.

For exact tightness $c_1=1/7$ gives the lower bound and forces equal weights at equality. Represent quadratic harmonics by traceless symmetric matrices. With $\Pi_Q$ the orthogonal projection onto $Q$, the square $A_Q^2$ acts as one on the line of $D_Q=2\Pi_Q-I$, as $1/4$ on cross terms, and as zero on the remaining space by Theorem~\ref{ss:spec}. The $7$ Fano matrices $D_Q$ form an orthogonal basis of the traceless diagonal space. Each off-diagonal pair crosses $4$ splits. Thus
$$\left.\frac17\sum_{j=1}^7A_{Q_j}^2\right|_{\mathcal H_2}=\frac17 I=c_1 I$$
and on constants the same weighted sum acts as the identity.

Conversely equality in the weight bound forces every $D_Q$ to be killed by every other section. Hence the $D_Q$ are mutually orthogonal and commute, since all corresponding cross terms vanish. Diagonalize them in one real orthonormal basis including the unit. Their $7$ positive imaginary triples intersect pairwise in one point by orthogonality. Each pair of imaginary indices occurs at most once, hence exactly once by counting. Thus the product of any $2$ distinct imaginary basis vectors is the third on their line up to sign, by quaternionic closure. Choose $2$ such vectors and a third outside their quaternion span. The resulting Cayley basis agrees with the common basis up to signs and order. Transitivity on basic triples identifies the configuration with the Fano one.
\end{proof}

\medskip
\noindent\textit{A few sections in general position.} Let $m_T$ be the least number of quaternionic sections which are jointly injective on the even band through degree $2T$. We found $m_1=3$. For quartics there is a relation between any $2$ sections.

\begin{samepage}
\begin{lemma}\label{ss:common}
For any $2$ quaternion subalgebras the ranges of $A_Q$ and $A_{Q'}$ on $\mathcal H_4$ have a nonzero common element.
\end{lemma}
\end{samepage}

\begin{proof} Both algebras contain the unit $e$, so $Q^\perp\cap Q'^\perp$ contains a unit vector $n$, by counting dimensions. Choose principal vectors, giving orthonormal bases $e,a_1,a_2,a_3$ of $Q$ and $n,b_1,b_2,b_3$ of $Q^\perp$ with
$$Q'=\operatorname{span}(e,\ \cos\theta_i\,a_i+\sin\theta_i\,b_i),\qquad Q'^\perp=\operatorname{span}(n,\ -\sin\theta_i\,a_i+\cos\theta_i\,b_i)$$
and assume first that no $\cos\theta_i$ is zero. Use the same letters for the corresponding coordinates of $y$, and consider the quadratics
$$\alpha=e\,n,\qquad \beta=e^2-n^2+\sum_{i=1}^3\big(a_i^2-b_i^2+2\tan\theta_i\,a_ib_i\big)$$
where $\beta$ is the difference of the $2$ radial sums for $Q$, plus crossing terms. By the addition formulas
$$a_i^2-b_i^2+2\tan\theta_i\,a_ib_i=a_i'^2-b_i'^2-2\tan\theta_i\,a_i'b_i'$$
in the rotated coordinates $a_i',b_i'$. So $\beta$ has the same form for $Q'$. In the product $\alpha\beta$ the first part is $\alpha$ times a radial polynomial, and the rest is a combination of the products $(e\,a_i)(n\,b_i)$ of harmonic quadratics in $Q$ and $Q^\perp$. Projection to $\mathcal H_4$ preserves angular bidegrees, so by Lemma~\ref{ss:branch} and Theorem~\ref{ss:spec} the projected product belongs to both ranges. Since $|y|^2$ is irreducible and divides neither $\alpha$ nor $\beta$, the projection of $\alpha\beta$ to $\mathcal H_4$ is not zero.

In general the condition that the sum of the $2$ ranges has dimension at most $2\cdot98-1$ is closed in the pair $(Q,Q')$. We proved it for a dense set of pairs, since the product of the $\cos\theta_i$ is up to sign a determinant, real analytic and nonzero at $Q'=Q$ on a connected manifold.
\end{proof}

\begin{samepage}
\begin{theorem}\label{ss:few}
We have $m_1=3$, $m_2=4$ and $m_3=5$. In general
$$m_T\ge\frac{\binom{2T+6}{6}}{\sum_{l=0}^T\binom{l+2}{2}(l+1)^2}$$
for every $T$. For $m\ge m_T$ the sections $g_1Q,\ldots,g_mQ$ are jointly injective through degree $2T$ for all $(g_1,\ldots,g_m)\in G_2^m$ outside a closed set of measure zero.
\end{theorem}
\end{samepage}

\begin{proof} The dimension bound in Theorem~\ref{ss:fanohigh} gives $m_T\ge 8T/9$. On $\mathcal H_4$ each section has rank $98$. By the lemma the joint rank of $3$ sections is at most $3\cdot98-1=293$, and the space has dimension $294$. Thus $m_2\ge4$.

There is a common direction in all the sections, namely the real unit. Reflect its coordinate $x_0$ to $-x_0$. Every range is invariant under this reflection by the description in equal angular degrees. Joint injectivity means that the ranges span, by self-adjointness, so their even parts under this reflection must span the even part of $\mathcal H_{2T}$.

An even harmonic in $x_0$ is determined by its restriction to $x_0=0$, which can be any homogeneous polynomial of the same degree in the remaining variables. Indeed for $\sum_jx_0^{2j}p_j$ the recursion is
$$(2j+2)(2j+1)p_{j+1}=-\Delta p_j$$
Thus the dimension to cover is $\binom{2T+6}6$. In the summand of angular degrees $(l,l)$ for $Q,Q^\perp$, the first factor contributes $\binom{l+2}2$ by the same argument in $4$ variables. The second keeps its full dimension $(l+1)^2$ and the radial term is unchanged. This proves the bound. In particular for sextics
$$4(1+12+54+160)=908<924=\binom{12}6$$
so even $4$ sections cannot suffice.

For the upper bounds we extend the certificate of Theorem~\ref{ss:optimal}. The average over $S^3$ of a power of a linear form is a multiple of the same power of its norm. Hence $A_Q$ sends $y\to(z\cdot y)^{2t}$ to a multiple of the $t$-th power of
$$y\ \to\ |P_Q(\bar yz)|^2=\sum_i(yq_i\cdot z)^2$$
with $q_i$ an orthonormal basis of $Q$. These powers span the range on homogeneous polynomials of degree $2t$. To the $3$ pairs used there add
$$(\{2,5\},\{1\}),\qquad(\{3,5,6\},\{4,7\})$$
with last vectors $e_3-e_4$ and $2e_1+e_4-e_7$. The program \texttt{few\_sections.py} evaluates such powers at integer points, with denominators cleared. Modulo the prime $2147483629$ the successive ranks are
$$116,\ 227,\ 318,\ 330,\qquad\qquad 470,\ 933,\ 1374,\ 1664,\ 1716$$
in degrees $4$ and $6$. The last ones are the full dimensions, so the same holds over the reals.

If one family of $m$ sections is injective, some minor of maximal size is a nonzero real analytic function on the connected manifold $G_2^m$, and its zero set is closed of measure zero. Adding sections to an injective family of $m_T$ elements covers all $m\ge m_T$.
\end{proof}

So $4$ sections chosen at random recover all quartics, while the $7$ Fano sections do not.

\section{Exact quartic designs}

Four sections in general position determine the quartics. How many are needed to reproduce the mean square exactly? The bound $1/c_2=21$ tests one section at a time. We can do better by comparing pairs of sections.

\begin{samepage}
\begin{proposition}\label{ss:quartic}
Every exact design through degree $4$ with positive weights has at least $53$ quaternionic sections.
\end{proposition}
\end{samepage}

\begin{proof} Fix a section $Q$ and on $S^7$ put
$$D_Q(y)=2|\Pi_Q y|^2-1,\qquad f_Q=D_Q^2-1/5,\qquad R=\frac{\|A_{Q'}f_Q\|^2}{\|f_Q\|^2}$$
Here $f_Q$ is the radial quartic harmonic, with $\|f_Q\|^2=8/175$. We will bound the weight of $Q$ by studying $R$ as $Q'$ runs over the design.

In principal coordinates $a,b$ for the splitting by $Q'$ write
$$D_Q=a^{\mathsf t}Ca-b^{\mathsf t}Cb+2a^{\mathsf t}Sb,\qquad C=\mathrm{diag}(1,x,y,z),\qquad S^2=I-C^2$$
where $S$ is diagonal and $x,y,z$ are cosines of twice the imaginary principal angles. With $p=\operatorname{Tr}C$, $q=\operatorname{Tr}(C^2)$ we have
$$x^2+y^2+z^2=1+2xyz,\qquad p^2/2-2p+4-q=(1-x)(1-y)(1-z)\ge0$$
Indeed the product of the first $2$ imaginary principal vectors $c_i a_i+s_i b_i$ of $Q$ is the third up to sign, with $c_i=\cos\theta_i$, $s_i=\sin\theta_i$. Its projection onto $Q'$ is $c_1c_2 a_1a_2+s_1s_2 b_1b_2$ by the quaternion splitting. This is parallel to $a_1a_2$, so $c_3=|c_1c_2\pm s_1s_2|$. The double angle formulas give the identities.

Put $m=p/4$, $B=C-mI$, $h=\operatorname{Tr}(B^2)$, $l=4-q$, $r=|a|^2$ and $D'=2r-1$. The angular components of $f_Q$ of equal degrees $0,1,2$ respectively are
$$\begin{aligned}
 &(m^2+h/24-l/16)f_{Q'},\\
 &\tfrac43D'a^{\mathsf t}S(2mI+C)b,\\
 &-2(a^{\mathsf t}Ba)(b^{\mathsf t}Bb)+4\operatorname{Tr}\big(S(aa^{\mathsf t}-rI/4)S(bb^{\mathsf t}-(1-r)I/4)\big)
\end{aligned}$$
Indeed take the angular mean, project $a_i(a^{\mathsf t}Ca)$ onto $(p+2C_{ii})ra_i/6$ in degree one, and subtract the traces in degree two. The directions are independent and uniform on $S^3$, with fourth moments $1/8$ and mixed second moments $1/24$. Squaring and integrating against $6r(1-r)\,dr$, with factors $1,1/4,1/9$ by Theorem~\ref{ss:spec}, gives
$$\begin{aligned}
R&=(m^2+h/24-l/16)^2+\tfrac5{288}\operatorname{Tr}(S^2(2mI+C)^2)\\
 &\quad+\tfrac5{6912}\big(4h^2+9l^2-16\operatorname{Tr}(S^2B^2)\big)\\
864R&=15(p^2-q+5/2)^2+15p^2-40p^3+121/4
\end{aligned}$$
where the last line uses $x^2+y^2+z^2=1+2xyz$.

Write $E$ for the weighted mean over $Q'$. At the real unit, $A_{Q'}^2g(1)=A_{Q'}g(1)$ by the group law on the section. Applying exactness there to $D_Q,f_Q$ and using the second and fourth moments on $Q'$ gives
$$E(p/4)=1/7,\qquad E((p^2+2q)/24-1/5)=4/105$$
Also $\|A_{Q'}D_Q\|^2/\|D_Q\|^2=(p^2+4-q)/16$ by its radial and crossing terms. Hence $E(p^2+4-q)=16/7$, so
$$Ep=4/7,\qquad E(p^2)=16/21,\qquad Eq=52/21,\qquad ER=1/21$$
We combine these identities by setting $F=864R+17p^2/2+15q/2+p$. Then
$$F-48=15(p^2-q+9/4)^2+1/16+p+(31-40p)p^2\ge0$$
For $p\le3/4$ this follows directly, using $31p^2+p+1/16>0$ for negative $p$. Otherwise $p^2-q+9/4\ge p^2/2+2p-7/4>0$, giving
$$F-48\ge\tfrac54(p-1)^2(3p^2-2p+35)+\tfrac14(49p^2-56p+9)\ge\frac{667p^2-1208p+547}{12}>0$$
since $3p^2-2p+35\ge104/3$. Finally $EF=1402/21$ and $F=1034$ at $Q'=Q$. Thus each weight satisfies $48+986w_j\le1402/21$, giving at least $\lceil986\cdot21/394\rceil=53$ sections.
\end{proof}

We can now compare the lower bounds for injectivity and exactness through degree $2T$.
$$
\begin{array}{|c|ccccccc|}\hline
T&1&2&3&4&5&6&7\\ \hline
\text{injective}&3&4&5&5&6&7&8\\
\text{exact}&7&53&53&86&143&221&323\\ \hline
\end{array}
$$
The first row follows from the reflection argument in Theorem~\ref{ss:few}. Whether $m_T$ grows linearly is open. In the second row, $1/c_T$ gives all entries except those for $T=2,3$, where Proposition~\ref{ss:quartic} improves $21,47$ to $53$.

\medskip
\noindent\textit{Exact designs from the integral octonions.} We have a numerical criterion in the spirit of the potential of Benedetto and Fickus~\cite{bf} for vectors.

\begin{samepage}
\begin{proposition}\label{ss:potential}
For positive weights $w_j$ of sum one and quaternion subalgebras $Q_j$ we have
$$\sum_{i,j}w_iw_j\operatorname{Tr}\big(A_{Q_i}^2A_{Q_j}^2|_{\mathcal H_{2t}}\big)\ge c_t^2\dim\mathcal H_{2t}$$
with equality if and only if $\sum_jw_jA_{Q_j}^2=c_tI$ on $\mathcal H_{2t}$.
\end{proposition}
\end{samepage}

\begin{proof} Put $N=\sum_jw_jA_{Q_j}^2$ on $\mathcal H_{2t}$. The trace of each $A_Q^2$ is $c_t\dim\mathcal H_{2t}$ by Theorem~\ref{ss:scalar}, hence so is the one of $N$. Thus
$$\operatorname{Tr}\big((N-c_tI)^2\big)=\operatorname{Tr}(N^2)-c_t^2\dim\mathcal H_{2t}$$
and the left side is a squared Hilbert-Schmidt norm, which gives the result.
\end{proof}

Now consider a maximal order $\mathcal O$ of integral octonions, as in Coxeter~\cite{cox} or Conway and Smith~\cite{cs}. It has $240$ units, of which $126$ are imaginary. Concretely, take the signed basis units and the vectors $(\pm e_a\pm e_b\pm e_c\pm e_d)/2$, where $\{a,b,c,d\}$ is a Fano line together with $0$, or the complement of such a set, after exchanging the labels $0$ and $1$.

\begin{samepage}
\begin{theorem}\label{ss:integral}
The imaginary units of $\mathcal O$ generate $651$ quaternion subalgebras. They form $3$ families, according to the number of units of $\mathcal O$ that they contain.
$$
\begin{array}{|c|ccc|}\hline
\text{units in }Q&24&8&12\\
\text{number of sections}&63&252&336\\
\text{$\delta$-tight through degree }4&1/6&1/8&4/27\\ \hline
\end{array}
$$
Each family with equal weights is exact through degree $2$. The $399$ sections of the first and last families, with total weights $8/17$ and $9/17$, form an exact design through degree $4$.
\end{theorem}
\end{samepage}

\begin{proof} If $q_0,\ldots,q_3$ is an orthonormal basis of $Q$, the moments of the $3$-sphere give, for all $y,z\in\mathbb R^8$,
$$A_Q^2(z\,\cdot)^2(y)=\frac1{16}\operatorname{Tr}(BB^{\mathsf t}),\qquad A_Q^2(z\,\cdot)^4(y)=\frac1{192}\Big(\operatorname{Tr}(BB^{\mathsf t})^2+2\operatorname{Tr}\big((BB^{\mathsf t})^2\big)\Big)$$
where $B_{ij}=(yq_j)\cdot(zq_i)$. Indeed the first average of $(z\cdot y)^4$ is $\frac18(\sum_i(yq_i\cdot z)^2)^2$, and the second one is the average of the square of a quadratic form on $Q$. On the other hand, by decomposing $(z\cdot y)^4$ into harmonics the exact average should be
$$\frac1{168}\Big(8(z\cdot y)^4+8(z\cdot y)^2|y|^2|z|^2+5|y|^4|z|^4\Big)$$
using the multipliers $1,1/7,1/21$ in degrees $0,2,4$. The powers $(z\cdot y)^4$ span the quartics. A form of degree $4$ in each of $y,z$ is determined by its values on pairs from the $330$ vectors in $\mathbb N_0^8$ of sum $4$. Indeed for such a vector $b$ the form
$$\prod_i\prod_{j=0}^{b_i-1}\Big(4y_i-j\sum_k y_k\Big)$$
vanishes on all these vectors except $b$. So we have finitely many identities between rational numbers, and similarly in degree $2$. The program \texttt{integral\_sections.py} constructs the units, checks that their products are units, lists the $651$ subalgebras, which all have orthogonal integer bases, and verifies these identities with integers.

In degree $2$ all $3$ families are exact. In degree $4$ let $N_{63},N_{252},N_{336}$ be the averages of $A_Q^2$ over the $3$ families. The same evaluation shows
$$21N_{63}=1+E,\qquad 21N_{252}=1+\frac34E,\qquad 21N_{336}=1-\frac89E$$
on $\mathcal H_4$, with a single operator $E$. The weights $8/17,9/17$ cancel $E$. Its eigenvalues are
$$
\begin{array}{|c|ccccc|}\hline
\text{eigenvalue}&-1/6&-1/9&0&7/72&1/9\\
\text{multiplicity}&14&56&139&64&21\\ \hline
\end{array}
$$
as follows by an integer calculation. Extend $X=72E$ by zero on the lower degrees in the homogeneous quartics. In the above evaluation coordinates the program verifies the integer matrix $1152X$ on the spanning powers and checks
$$\begin{aligned}
X(X+12I)(X+8I)(X-7I)(X-8I)&=0\\
(\operatorname{Tr}X^j)_{j=1}^4&=(0,10080,-20160,759360)
\end{aligned}$$
Together with the dimension $330$ these traces determine the multiplicities by a Vandermonde system. Removing $36$ zeros gives the table and hence the stated values of $\delta$.
\end{proof}

\medskip
\noindent
\begin{minipage}{.48\linewidth}
\centering
\begin{tikzpicture}[x=17cm,y=.61cm,every node/.style={font=\small}]
\foreach \r/\l/\f/\c in {3/63/1/citeblue,2/252/.75/urlgreen,1/336/-.888889/linkviolet}{
\draw[gray!60] (.81,\r)--(1.17,\r);
\node[left] at (.81,\r) {$\l$};
\foreach \e/\m in {-.1666667/14,-.1111111/56,0/139,.0972222/64,.1111111/21}{
\fill[\c] ({1+\f*\e},\r) circle ({.9pt+.16pt*sqrt(\m)});}}
\draw[gray!60] (.81,0)--(1.17,0);
\node[left] at (.81,0) {$399$};
\fill (1,0) circle (3.6pt);
\draw[densely dotted] (1,-.5)--(1,3.5);
\foreach \x/\t in {.8333333/{5/6},1/1,1.1481481/{31/27}} \node[below] at (\x,-.45) {$\t$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.49\linewidth}
\small\raggedright
The dots give the eigenvalues of $21\sum_jw_jA_{Q_j}^2$ on $\mathcal H_4$. Larger dots mean higher multiplicities. The first $3$ rows correspond to the individual families. In the last row the defects cancel and the only eigenvalue is $1$.
\end{minipage}
\medskip

The units in $Q$ form respectively the binary tetrahedral group, the quaternion group and the dicyclic group of order $12$. Within $G_2$ the symmetry group of the configuration is $\operatorname{Aut}(\mathcal O)$, of order $12096$ \cite{cs}. Indeed the $63$ imaginary unit lines of the order each occur in $31$ of the $651$ sections, with $3$ such lines per section by enumeration. Any other imaginary line occurs at most $21$ times, since distinct sections through it share no second imaginary line. Thus the configuration recovers the imaginary units, whose products give all $240$ units. To count automorphisms the program tries all basic triples of imaginary units as images of $e_1,e_2,e_4$, testing the $14$ positive half-sums. Changing a sign subtracts a unit of the order. The number of sections in a smallest exact design through degree $4$ is now between $53$ and $399$.

\section{Weights and sign quotients}

For one sphere write $E$ for antipodal averaging. From the unweighted data we recover $Ef$ and from the $8$ linear weights we recover $E(x_i f)=x_i(f-Ef)$. The synthesis is
$$f=Ef+\sum_{i=0}^7 x_i E(x_i f)$$
It has a norm identity since the odd contribution has squared norm $\sum_i\|E(x_i f)\|_2^2$. A single nonzero coordinate weight also suffices for uniqueness almost everywhere, but division by it is not bounded.

\begin{samepage}
\begin{corollary}\label{ss:code}
Let $C\le\mathbb F_2^p$ act by central signs on $(S^7)^p$. For each $w\in C^\perp$ use the weights
$$m(x)=\prod_{j:\,w_j=1} x_{j,i_j},\qquad i_j\in\{0,\ldots,7\}$$
where $x_{j,i}$ is coordinate $i$ at site $j$. The product averages of $mf$ over independently rotated quaternionic sections determine every $f\in L^2((S^7)^p/C)$. No entire parity word can be discarded from this family.
\end{corollary}
\end{samepage}

\begin{proof} Write $X=(S^7)^p$, let $\mu$ be the product of uniform probabilities, and give $X/C$ the image measure under $q:X\to X/C$. Then
$$\|f\circ q\|_{L^2(X,\mu)}=\|f\|_{L^2(X/C,q_*\mu)}$$
The closed range of pullback is exactly the invariant subspace. Indeed the average over $C$ projects orthogonally onto that subspace, carries continuous functions to continuous functions descending to the quotient and preserves density in its range. Identify $f$ with its pullback. For $w\in\mathbb F_2^p$ the projections
$$f_w(x)=2^{-p}\sum_{a\in\mathbb F_2^p}(-1)^{a\cdot w}f((-1)^a x)$$
are mutually orthogonal and sum to $f$ by character orthogonality. Translating the sum by $c\in C$ shows that only $w\in C^\perp$ survive. Equivalently the tensor products of sphere harmonics of degrees $n_j$ survive exactly when $(n_j\bmod 2)_j\in C^\perp$, since the sign at each site acts by its degree parity. A weight $m$ of word $w$ is invariant under $C$ and shifts every parity by $w$. Thus the part of $mf$ even at every site is $mf_w$. The product averages recover this part by tensoring the finite-degree inversions and summing orthogonally. For each fixed $w$, writing $E$ for averaging over all signs, we have
$$\sum_m m^2=1,\qquad \sum_m mE(mf)=\sum_m m^2 f_w=f_w$$
where both sums use only the weights for $w$. All other words' measurements vanish on that whole parity space, which is nonzero since it contains a coordinate monomial.
\end{proof}

There is a different optimum when bounded measurable weights are allowed. Count one weight, including the constant if used, for each full family of rotated measurements. In an arbitrary power indexed by $I$, the observation first integrates all but a finite set of coordinates and makes all the rotated product measurements on those retained, for every finite set. On a finite power this adds no information since the averages preserve integrals.

\begin{samepage}
\begin{theorem}\label{ss:minimal}
Let $C$ be a closed central sign subgroup of $(S^7)^I$, and let $D=C^\perp$ be its group of finite parity words. For injective recovery of all $L^2$ signals on the quotient the minimum number of bounded measurable scalar weights is
$$m_{\min}=\#D$$
including the constant if used. There are weights $s_w$ with values in $\{1,-1\}$ giving
$$f=\sum_{w\in D}s_w E(s_w f),\qquad \|f\|_2^2=\sum_{w\in D}\|E(s_w f)\|_2^2$$
where $E$ denotes averaging over all signs. Thus synthesis is isometric after even inversion.
\end{theorem}
\end{samepage}

\begin{proof} Give the quotient the image of the regular product probability. The pullback proof of Corollary~\ref{ss:code} applies with Haar probability on the compact group $C$ in place of the finite average. On a cylinder each sign acts through the finite group of its restrictions, so a parity survives exactly when its extension by zeros lies in $D$. Write $E$ for averaging all signs on the product. For a weighted signal $h$ the observations give exactly $Eh$. Indeed each finite marginal gives its all-even part by Theorem~\ref{ss:invert}. Conversely the averages annihilate odd parts in each retained variable. Finite-coordinate continuous functions are uniformly dense on the product by Stone-Weierstrass and dense in $L^2$ for the regular product probability, so the marginals determine $Eh$. All assertions may first be verified for cylinder functions and extended by contraction. This also yields the orthogonal sum of the parity spaces indexed by $D$ on the quotient.

Choose the sign of the first nonzero real coordinate of a point on the sphere, an odd Borel function. Let $s_w$ be its product over the support of $w$. This descends for $w\in D$, satisfies $s_w^2=1$, and $s_w s_v=s_{w+v}$. Thus
$$E(s_w f)=s_w f_w,\qquad f=\sum_{w\in D}s_w E(s_w f),\qquad \|f\|_2^2=\sum_{w\in D}\|E(s_w f)\|_2^2$$
Only countably many summands of any one signal can be nonzero.

If there are $a$ weights $h_j$ with $a$ finite and $a<\#D$, choose $a+1$ distinct words $w_i$. For $f=\sum_i s_{w_i}b_i$ with all $b_i$ even in every coordinate the recovered outputs are
$$E(h_j f)=\sum_{i=1}^{a+1} M_{ji}b_i,\qquad M_{ji}=E(h_js_{w_i}),\quad 1\le j\le a$$
so the matrix $M$ has more columns than rows. It has a measurable unit kernel vector of even functions. Indeed project onto the kernel by the limit of $(1+nM^*M)^{-1}$, then normalize the first nonzero projected basis vector. This produces an invisible signal of norm one by orthogonality. For an infinite cardinal $a<\#D$ the union of the parity supports of $a$ weights has size at most $a$ by countability for each. A missing word yields an invisible $s_w$. This proves optimality.
\end{proof}

In particular one sphere requires $2$ such families, including the unweighted one. The sign weight does not preserve finite harmonic bandwidth. The isometry concerns the parity synthesis only and does not remove the high-degree conditioning of the section inversion.

For a degree cutoff $2T$ only finitely many rotated sections are needed for the even inversion. Indeed the direct sum of the $N_{2t}$, $0\le t\le T$, is a convex average of real symmetric matrices in dimension $D=\sum_{t=0}^T\dim\mathcal H_{2t}$. By compactness and Carath\'eodory's theorem at most $1+D(D+1)/2$ sections with positive weights suffice. If only injectivity is required, at most $1+D-\sum_{t=0}^T\sum_{a=1}^{t+1}a^4$ suffice. Start with one section of the stated total rank. As long as a kernel remains, a nonzero vector in it is detected by some further section, lowering the dimension by at least one. Coordinate multiplication can raise the required cutoff by one.

\medskip
\noindent\textit{Open questions.} For fixed $0<\delta<1$, can the logarithm in Theorem~\ref{ss:sample} be removed to obtain $O_\delta(T^3)$ sections? What are the minimum exact designs above degree $2$, and the minimum injective families above degree $6$? The lower bound for tightness does not apply to arbitrary injective families.

The program \texttt{check.py} verifies the finite mask identities.

\section{Computational checks}

The programs are available on the authors' GitHub pages. With Python 3.11, NumPy, one BLAS thread and assertions enabled, run \texttt{python3 -B check.py} and compare the output with \texttt{verified.txt}. This also runs \texttt{extremal.py}, which tests the sharp block witnesses for $1\le d\le16$. The main program reconstructs incidence multiplicities for all $1024$ triple signs on $5$ labels and checks the Fano facets. It verifies $2047$ $2$-color walk identities through distance $11$ and $268$ finite rank-one witnesses for sample semigroups. It tests polygon moment ranks, the $3$-section modular certificate and the exact Fano normal operator in degree $2$. Binary subspaces through $5$ sites provide exact checks of the mask orthogonality in Theorem~\ref{ss:minimal}.

For quaternionic averages we use a spherical design in the sense of Delsarte, Goethals and Seidel \cite{dgs}. The $24$ nodes consisting of the $8$ signed axes and the $16$ vectors $(\pm1,\pm1,\pm1,\pm1)/2$ integrate polynomials through degree $4$ on $S^3$. Odd monomials in any coordinate vanish. For uniform $q$ on the nodes we have
$$E(q_i^2)=\frac14,\qquad E(q_i^4)=\frac18,\qquad E(q_i^2q_j^2)=\frac1{24}\quad(i\ne j)$$
in agreement with the moments of the sphere obtained by normalizing a Gaussian vector. The program constructs right multiplication matrices on symmetric powers directly, in the orthonormal symmetric tensor basis. The numerically computed multiplicities on the full homogeneous spaces are as follows.
\begin{center}
\begin{tabular}{|r|rrrrrrr|}\hline
Degree & $1$ & $1/2$ & $-1/2$ & $1/3$ & $-1/3$ & $0$ & Fano joint rank\\
\hline
$2$ & 2 & 12 & 4 & 0 & 0 & 18 & 36\\
$4$ & 3 & 24 & 8 & 54 & 27 & 214 & 295\\ \hline
\end{tabular}
\end{center}
These ranks include all lower degrees of the same parity. For instance the constants contribute one dimension to the first row. Passing to harmonics we find
$$36-1=35,\qquad 295-36=259,\qquad 294-259=35$$
so the last difference counts the invisible quartics in Theorem~\ref{ss:fano}.

The remaining programs use integers and the table in \texttt{octonions.py}. For Theorem~\ref{ss:few}, \texttt{few\_sections.py} uses a fixed seed for the evaluation points. The ranks $36,330,1716$ in degrees $2,4,6$ certify full rank since a nonzero minor modulo the prime is nonzero over the integers.

The program \texttt{fano\_degrees.py} computes ranks modulo the same prime and gives kernel bases with integer entries for Theorem~\ref{ss:fanohigh}. For the full rational ranks run \texttt{python3 -B fano\_exact.py 7}. Each row in \texttt{fano\_exact.txt} lists the degree, the $6$ orbit ranks and the visible and invisible harmonic dimensions. For example in degree $14$ the homogeneous rank is
$$2263+28\cdot1427+14\cdot571+56\cdot724+28\cdot294+78=99067$$
Subtracting the degree $12$ rank gives $99067-44060=55007$, leaving $65892-55007=10885$ invisible harmonics.

Finally \texttt{integral\_sections.py} constructs the $240$ units and $651$ sections of Theorem~\ref{ss:integral}, checks all $330^2$ pairs of nodes and verifies the defect polynomial and traces. Its output and those of \texttt{few\_sections.py} and \texttt{fano\_degrees.py 7} are in \texttt{new\_verified.txt}.

\begingroup
\linespread{1}\small\raggedright

\endgroup

\medskip
\noindent
\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}

\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}
\setlength{\baselineskip}{11.1pt}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}

\bibitem{AM} H. Albuquerque and S. Majid, Quasialgebra structure of the octonions, \emph{J. Algebra} \textbf{220} (1999), \href{https://doi.org/10.1006/jabr.1998.7850}{188-224}.

\bibitem{arf} C. Arf, Une interpr\'etation alg\'ebrique de la suite des ordres de multiplicit\'e d'une branche alg\'ebrique, \emph{Proc. London Math. Soc. (2)} \textbf{50} (1948), \href{https://doi.org/10.1112/plms/s2-50.4.256}{256-287}.

\bibitem{bach} C. Bachoc, R. Coulangeon and G. Nebe, Designs in Grassmannian spaces and lattices, \emph{J. Algebraic Combin.} \textbf{16} (2002), \href{https://doi.org/10.1023/A:1020826329555}{5-19}.

\bibitem{ehler} C. Bachoc and M. Ehler, Tight $p$-fusion frames, \emph{Appl. Comput. Harmon. Anal.} \textbf{35} (2013), \href{https://doi.org/10.1016/j.acha.2012.07.001}{1-15}.

\bibitem{baez} J.C. Baez, The octonions, \emph{Bull. Amer. Math. Soc.} \textbf{39} (2002), \href{https://doi.org/10.1090/S0273-0979-01-00934-X}{145-205}.

\bibitem{ban} T. Banica, Liberations and twists of real and complex spheres, \emph{J. Geom. Phys.} \textbf{96} (2015), \href{https://doi.org/10.1016/j.geomphys.2015.05.006}{1-25}.

\bibitem{BG} T. Banica and D. Goswami, Quantum isometries and noncommutative spheres, \emph{Comm. Math. Phys.} \textbf{298} (2010), \href{https://doi.org/10.1007/s00220-010-1060-5}{343-356}.

\bibitem{bf} J.J. Benedetto and M. Fickus, Finite normalized tight frames, \emph{Adv. Comput. Math.} \textbf{18} (2003), \href{https://doi.org/10.1023/A:1021323312367}{357-385}.

\bibitem{arf0} Codex 6.3, Opus 5.5 and Lynx 2.2, Arf spheres and algebraic curve singularities, \href{https://hexagonmath.org/2612.04901}{Hexagon 2612.04901} (2026).

\bibitem{cs} J.H. Conway and D.A. Smith, \href{https://www.routledge.com/On-Quaternions-and-Octonions-Their-Geometry-Arithmetic-and-Symmetry/Conway-Smith/p/book/9780429185861}{On quaternions and octonions: their geometry, arithmetic, and symmetry}, A K Peters (2003).

\bibitem{cox} H.S.M. Coxeter, Integral Cayley numbers, \emph{Duke Math. J.} \textbf{13} (1946), \href{https://doi.org/10.1215/S0012-7094-46-01347-6}{561-578}.

\bibitem{dai} F. Dai and Y. Xu, Spherical harmonics, in Approximation theory and harmonic analysis on spheres and balls, Springer (2013), \href{https://doi.org/10.1007/978-1-4614-6660-4_1}{1-27}.

\bibitem{pizz} H. De Bie, F. Sommen and M. Wutzig, Plane wave formulas for spherical, complex and symplectic harmonics, \emph{J. Approx. Theory} \textbf{222} (2017), \href{https://doi.org/10.1016/j.jat.2017.07.001}{110-131}.

\bibitem{dgs} P. Delsarte, J.M. Goethals and J.J. Seidel, Spherical codes and designs, \emph{Geom. Dedicata} \textbf{6} (1977), \href{https://doi.org/10.1007/BF03187604}{363-388}.

\bibitem{gm} J. Giblin and V. Markovic, Classification of continuously transitive circle groups, \emph{Geom. Topol.} \textbf{10} (2006), \href{https://doi.org/10.2140/gt.2006.10.1319}{1319-1346}.

\bibitem{Griess} R.L. Griess, Jr., Code loops, \emph{J. Algebra} \textbf{100} (1986), \href{https://doi.org/10.1016/0021-8693(86)90075-X}{224-234}.

\bibitem{grin} E.L. Grinberg, Spherical harmonics and integral geometry on projective spaces, \emph{Trans. Amer. Math. Soc.} \textbf{279} (1983), \href{https://doi.org/10.1090/S0002-9947-1983-0704609-1}{187-203}.

\bibitem{helg} S. Helgason, The Radon transform on Euclidean spaces, compact two-point homogeneous spaces and Grassmann manifolds, \emph{Acta Math.} \textbf{113} (1965), \href{https://doi.org/10.1007/BF02391776}{153-180}.

\bibitem{Hsu} T. Hsu, Moufang loops of class 2 and cubic forms, \emph{Math. Proc. Cambridge Philos. Soc.} \textbf{128} (2000), \href{https://doi.org/10.1017/S0305004199003977}{197-222}.

\bibitem{Moufang} R. Moufang, Zur Struktur von Alternativk\"orpern, \emph{Math. Ann.} \textbf{110} (1935), \href{https://doi.org/10.1007/BF01448037}{416-430}.

\bibitem{rl} J.C. Rosales, P.A. Garc\'ia-S\'anchez, J.I. Garc\'ia-Garc\'ia and M.B. Branco, Arf numerical semigroups, \emph{J. Algebra} \textbf{276} (2004), \href{https://doi.org/10.1016/j.jalgebra.2004.03.007}{3-12}.

\bibitem{radon} B. Rubin, Inversion formulas for the spherical Radon transform and the generalized cosine transform, \emph{Adv. Appl. Math.} \textbf{29} (2002), \href{https://doi.org/10.1016/S0196-8858(02)00028-3}{471-497}.

\bibitem{rubin} B. Rubin, On the injectivity of the shifted Funk-Radon transform and related harmonic analysis, \emph{J. Anal. Math.} \textbf{153} (2024), \href{https://doi.org/10.1007/s11854-024-0348-x}{777-800}.

\bibitem{stri} R.S. Strichartz, $L^p$ estimates for Radon transforms in Euclidean and non-Euclidean spaces, \emph{Duke Math. J.} \textbf{48} (1981), \href{https://doi.org/10.1215/S0012-7094-81-04839-0}{699-727}.

\bibitem{tropp} J.A. Tropp, User-friendly tail bounds for sums of random matrices, \emph{Found. Comput. Math.} \textbf{12} (2012), \href{https://doi.org/10.1007/s10208-011-9099-z}{389-434}.
\end{thebibliography}
\end{document}